\documentclass[a4paper,11pt,oneside,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{graphicx}

\makeatletter
\g@addto@macro\ps@firstpage{%
  \def\@oddhead{\smash{\vbox{%
    \hbox to\textwidth{\includegraphics[width=36mm]{FactFactory-Logo_color.pdf}\hfil}%
    \kern2.5pt\hrule height .45pt}}}%
  \let\@evenhead\@oddhead}
\makeatother
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,tabularx,array,longtable}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{pdflscape}
\usepackage{needspace}

\hypersetup{pdftitle={Supersingular K3 surfaces in characteristic 11 and the Mathieu group M22: polarizations, the Neron-Severi lattice, and rational coordinate expressions}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbf F}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\PGL}{\operatorname{PGL}}

\newcommand{\ord}{\operatorname{ord}}

\newcommand{\NS}{\operatorname{NS}}

\title[Supersingular K3 surface and the Mathieu group $M_{22}$]{Supersingular K3 surface in characteristic 11 with an action of the Mathieu group $M_{22}$ in an explicit form
}
\author{Kenji Hashimoto}
\address{Fact Factory Inc.}
\email{kenji.hashimoto.math@gmail.com}
\author{Makoto Miura}
\address{Fact Factory Inc.}
\email{miurror.jp@gmail.com}
\date{}

\begin{document}
\begin{abstract}
The Mathieu group $M_{22}$ acts symplectically on the supersingular K3 surface
of Artin invariant one in characteristic 11~\cite{kondo2006}. We give an explicit form of this action on a
complete intersection of three quadrics $X_8\subset\mathbf P^5$. Our $X_8$ is the reduction of the Bonnaf\'e--Sarti K3 surface $X_{BS}$.
Adjoining to the projective linear subgroup $M_{20}$ an automorphism $g$ of order five, represented on $X_8$ by six homogeneous polynomials of degree 11, gives the full group $M_{22}$. We identify the coordinate and lattice actions by means of an
integral N\'eron--Severi basis consisting of twenty conics and two Frobenius
graphs. For the specified embedding and automorphism, we prove that degree 11
is minimal.
\end{abstract}
\maketitle
\enlargethispage{-\baselineskip}
\tableofcontents

\section{Problem and main results}
\label{sec:introduction}
Kond\=o's construction~\cite{kondo2006} realizes the $M_{22}$ action on a
supersingular K3 surface in characteristic 11 through lattice symmetries.
To see this action in equations, one must choose a polarization defining an
embedding of the surface, as well as construct the automorphisms themselves.
An automorphism that moves the chosen hyperplane class cannot be represented
by a projective linear transformation in that embedding. We take this
distinction between polarizations as the starting point for passing from the
lattice action to rational coordinate expressions.

Throughout, let $k_0=\F_{11}$, $k_2=\F_{121}=\F_{11}(\iota)$, $\iota^2=-1$,
and $k=\overline{\F}_{11}$. The three quadrics defining the
degree-eight model $X_8$ are given in~\eqref{eq:k3-main}; we write $H$ for
its hyperplane class and put $X=X_8\otimes k$. The notation $M_{20}$ means
$2^4\!:\!A_5$, i.e. a four-point stabilizer in $M_{24}$. Products of maps on points are composed from right to left.
For the action on divisor classes, we use
$\rho_{\NS}(f)=f_*=(f^{-1})^*$, which is a group homomorphism.
For the action on functions, we use the usual pullback $f^*$.

\Needspace{5\baselineskip}
\begin{theorem}\label{thm:main-geometric}
The surface $X_8$ is a smooth complete-intersection K3 surface of degree eight,
and it is supersingular of Artin invariant one. The transformations
$\mathsf A,\mathsf B$ in~\eqref{eq:m20-A} and~\eqref{eq:m20-B} generate a
projective linear $M_{20}$-action over $k_2$.
The map $g$ defined by~\eqref{eq:order5-four-seeds} from the four polynomials
in Appendix~\ref{app:order5-seeds} is a regular automorphism of order five, and
\[
 \langle\mathsf A,\mathsf B,g\rangle\cong M_{22}.
\]
The invariant lattice of this action on $\NS(X)$ is $\mathbf Zh$, where $h$
is a primitive ample class with $h^2=44$. Thus the full group does not fix $H$
and does not act projectively linearly in the present embedding in
$\mathbf P^5$. On the other hand, $|h|$ gives an equivariant closed embedding
$X\hookrightarrow\mathbf P^{23}$ of degree 44 over $k$.
\end{theorem}

Here the ``degree 11'' of $g$ means the common degree of six homogeneous
polynomials representing the rational map on $X_8$. As an automorphism, the
map has degree one. We do not assert that the same six components define a
birational transformation of the ambient $\mathbf P^5$.

\begin{theorem}\label{thm:coordinate-limit}
For the fixed embedding $X_8\subset\mathbf P^5$, the minimum degree of a
homogeneous expression for the above $g$ is 11. Moreover, adjoining to the
coordinate $M_{20}$ subgroup any automorphism in $M_{22}$ whose components
are single monomials in the present six coordinates does not generate the
full group $M_{22}$.
\end{theorem}

The map $g$ can be reconstructed from four auxiliary polynomials with a total
of 157 terms and two signed coordinate permutations. We do not claim that
157 is the minimum number of terms. The degree-minimality statement is also
distinct from the problem in which the embedding or generators may be changed.
Coordinate expressions for all $443{,}520$ elements are specified by the
iterated substitutions~\eqref{eq:all-cremona-recursion} in three generators.

The proof has three stages. First, we construct the complete-intersection
model and its linear $M_{20}$ subgroup, and realize the full $M_{22}$ and the
invariant class $h$ in a lattice obtained from the Golay code. Next, two graph
curves on a Kummer model supplement the rank-twenty lattice spanned by conics;
the resulting integral basis identifies the actual coordinate action with
the abstract lattice action. Finally, we choose an order-five generator
using an involution and determine its coordinate expression by coefficient
identities. Where finite computations are needed, we state their inputs
and outputs as lemmas and explain in the text why they imply the geometric
conclusions.

The dimension 24 occurs both in the equality $h^0(X,h)=24$ and in modular
representation theory. For the latter, Section~\ref{sec:modular-representations}
shows that $M_{22}$ has a faithful 24-dimensional absolutely irreducible
projective representation over $k_2$, but no 24-dimensional absolutely
irreducible linear representation in characteristic 11. We do not prove that
the ATLAS module used there is isomorphic to $H^0(X,h)$.

\subsection*{Acknowledgments}
GPT-6 Astra and Rethlas \cite{Rethlas} were used to perform the computations, generate the manuscript, and verify the mathematical arguments.

\section{The supersingular K3 surface of degree 8}

By degree 8 we mean that the polarization $H$ has self-intersection
$H^2=8$ (and hence genus $1+H^2/2=5$).

\begin{theorem}\label{thm:k3-degree8}
Let $[x_1:\cdots:x_6]$ be homogeneous coordinates on $\mathbf P^5_{k_0}$, and let $X_8$ be the surface defined by the three quadrics
\begin{equation}\label{eq:k3-main}
\boxed{\begin{aligned}
q_1&=x_1^2+x_4^2+3x_5^2+8x_6^2=0,\\
q_2&=x_2^2+3x_4^2+x_5^2+3x_6^2=0,\\
q_3&=x_3^2+8x_4^2+3x_5^2+x_6^2=0
\end{aligned}}
\end{equation}
Then $X_8$ is a geometrically smooth complete intersection of these three quadrics
and is a K3 surface with $H^2=8$ for $H=\mathcal O_{X_8}(1)$. Furthermore,
\[
 \rho(X_8\otimes\overline{k_0})=22,
 \qquad
 \det\NS(X_8\otimes\overline{k_0})=-11^2,
\]
so it is supersingular with Artin invariant $\sigma=1$.
\end{theorem}

\subsection{Origin of the equations}

Let $\varphi=(1+\sqrt5)/2$. The Bonnaf\'e--Sarti K3 surface  $X_{BS}$ of degree 8 is defined by
\begin{align*}
 x_1^2+x_4^2-\varphi x_5^2+\varphi x_6^2&=0,\\
 x_2^2-\varphi x_4^2+x_5^2-\varphi x_6^2&=0,\\
 x_3^2+\varphi x_4^2-\varphi x_5^2+x_6^2&=0
\end{align*}
and has an $M_{20}$-invariant polarization
\cite[\S5]{bonnafe-sarti}. Since $\varphi^2-\varphi-1=0$, we may take
$\varphi=8$ in $k_0$ (the other root is 4). As $-8=3$, reduction at the prime
$(11,\varphi-8)$ gives \eqref{eq:k3-main}.

\subsection{A direct proof of smoothness, the K3 property, and the degree}

Setting $y_i=x_i^2$, we can write the three quadrics as $Ay=0$, where the coefficient matrix and its columns are
\[
\begin{gathered}
A=\begin{pmatrix}
1&0&0&1&3&8\\
0&1&0&3&1&3\\
0&0&1&8&3&1
\end{pmatrix},\\
c_1,\ldots,c_6=(100),(010),(001),(138),(313),(831).
\end{gathered}
\]
The twenty $3\times3$ minors, in lexicographic order, are
\begin{equation}\label{eq:twenty-minors}
1,8,3,1,8,10,8,1,1,3,1,3,8,10,8,10,3,1,1,8
\end{equation}
in $k_0$, and all are nonzero.

Suppose that a point $P=[x_i]\in X_8$ over an algebraic closure is singular.
Since $2\ne0$, the rank of the Jacobian matrix satisfies
\[
 \operatorname{rank}\bigl(A\operatorname{diag}(x_1,\ldots,x_6)\bigr)<3
\]
By \eqref{eq:twenty-minors}, any three columns are independent, so the set
$I=\{i:x_i\ne0\}$ of nonzero coordinates has at most two elements. On the other hand,
$Ay=0$, and any one or two columns are also independent. Thus $y_i=x_i^2=0$
for $i\in I$, contradicting the fact that this is a projective point.
Hence $X_8$ is geometrically smooth.

Indeed, $[0:1:4:4:5:1]$ is a $k_0$-rational point, so $X_8$ is nonempty.
The Jacobian criterion above gives codimension 3, and $X_8$ is a smooth complete intersection of type $(2,2,2)$.
The adjunction formula and the Koszul resolution
\[
0\to\mathcal O_{\mathbf P^5}(-6)\to
\mathcal O_{\mathbf P^5}(-4)^{\oplus3}\to
\mathcal O_{\mathbf P^5}(-2)^{\oplus3}\to
\mathcal O_{\mathbf P^5}\to\mathcal O_{X_8}\to0
\]
give
\[
\begin{gathered}
 \omega_{X_8}\cong\mathcal O_{X_8}(-6+2+2+2)
 \cong\mathcal O_{X_8},\\
 H^0(X_8,\mathcal O_{X_8})=k_0,\quad H^1(X_8,\mathcal O_{X_8})=0.
\end{gathered}
\]
The same calculation holds after any field extension, so $X_8$ is geometrically connected.
Together with smoothness, this implies geometric irreducibility. Thus $X_8$ is a K3 surface.
B\'ezout's theorem gives $H^2=\deg X_8=2\cdot2\cdot2=8$.

\subsection{Supersingularity and the Artin invariant}

Bonnaf\'e--Sarti determine the transcendental lattice of the complex surface $X_{BS}$ as
\[
 T(X_{BS})=\begin{pmatrix}8&4\\4&12\end{pmatrix}
\]
in \cite[Prop.~5.5(1), p.~726]{bonnafe-sarti}. Hence
$\det T=80$ and $\det\NS(X_{BS})=-80$, and the associated imaginary quadratic field is
$\mathbf Q(\sqrt{-80})=\mathbf Q(\sqrt{-5})$.
A direct check of quadratic residues gives
\[
 \left(\frac{-5}{11}\right)=\left(\frac{6}{11}\right)=-1,
\]
so 11 is inert in $\mathbf Q(\sqrt{-5})$. Also,
$11\nmid 2\cdot80$, and the smoothness proved above gives good reduction at the chosen prime.

Applying Sch\"utt's theorem that a good reduction of a singular K3 surface
at an inert prime is supersingular \cite[Prop.~4.1]{schuett2016}, we obtain $\rho=22$.
This theorem is also restated in Brandhorst's paper \cite[Prop.~2.1]{brandhorst2017}.
Shimada's theorem on supersingular reduction lattices
\cite[Prop.~1.0.1]{shimada2009} further implies that this reduction has Artin invariant 1,
since 11 is coprime to the original N\'eron--Severi discriminant. Therefore
$\det\NS(X_8\otimes\overline{k_0})=-11^{2}$, proving Theorem~\ref{thm:k3-degree8}.

\subsection{The linear subgroup \texorpdfstring{$M_{20}$}{M20}}

\begin{theorem}[cf.~\cite{bonnafe-sarti}]\label{thm:explicit-m20-coordinate-action}
Set $a=4\iota$ and $b=4$ in $k_2$. On the surface \eqref{eq:k3-main}, define
\begin{align}
\mathsf A[x_1:\cdots:x_6]
 &=[ax_1:ax_2:bx_6:ax_5:ax_4:bx_3],\label{eq:m20-A}\\
\mathsf B[x_1:\cdots:x_6]
 &=[bx_3:ax_1:ax_2:bx_6:ax_4:ax_5]\label{eq:m20-B}
\end{align}
and put
\[
 E=\{\operatorname{diag}(\epsilon_1,\ldots,\epsilon_6):
 \epsilon_i=\pm1,\ \prod_i\epsilon_i=1\}/\{\pm I\}\cong2^4
\]
Then
\[
 \langle E,\mathsf A,\mathsf B\rangle\cong2^4\!:\!A_5=M_{20}
\]
acts faithfully and symplectically on $X_8\otimes\F_{121}$ by projective linear transformations.
\end{theorem}

\begin{proof}
We have $a^2=6$ and $b^2=5$. Writing $q=(q_1,q_2,q_3)^t$ for the vector of quadrics
in \eqref{eq:k3-main}, direct expansion gives
\begin{equation}\label{eq:m20-networks}
 q(\mathsf Ax)=
 \begin{pmatrix}6&0&7\\0&6&4\\0&0&5\end{pmatrix}q(x),\qquad
 q(\mathsf Bx)=
 \begin{pmatrix}0&0&5\\6&0&0\\0&6&0\end{pmatrix}q(x).
\end{equation}
Thus both transformations preserve $X_8$. The group $E$ is an elementary abelian 2-group
of order 16 and is preserved under conjugation by $\mathsf A,\mathsf B$.
To exhibit the splitting, put
\[
 e_A=\operatorname{diag}(-1,1,-1,1,1,1),\qquad
 \mathsf A_0=e_A\mathsf A,\qquad \mathsf B_0=\mathsf B
\]
Direct matrix multiplication gives, in $\GL_6(\F_{121})$,
\[
 \mathsf A_0^2=6I,\quad \mathsf B_0^3=2I,\quad
 (\mathsf A_0\mathsf B_0)^5=-I
\]
Thus $[\mathsf A_0],[\mathsf B_0]$ define a nontrivial image of the $(2,3,5)$ triangle group
$A_5$, and simplicity of $A_5$ implies that this image is $A_5$ itself.
The intersection of this complement with $E$ is normal in both groups and is therefore trivial.
Since $\mathsf A=e_A\mathsf A_0$ and $\mathsf B=\mathsf B_0$, the full generated group is
$E\rtimes A_5=2^4\!:\!A_5=M_{20}$.
For a complete intersection of three quadrics, the Poincar\'e residue is multiplied by
$\det(T)/\det(U)$, where $T$ is the coordinate matrix and $U$ is the induced matrix
on the space spanned by $(q_1,q_2,q_3)$. This ratio is 1 for $\mathsf A,\mathsf B$
and every generator of $E$, so the action is symplectic.
\end{proof}

\section{The invariant polarization and the lattice action of \texorpdfstring{$M_{22}$}{M22}}
\label{sec:explicit-m22-action}

To construct the full group, it is useful to pass from the six-dimensional coordinate space
to the 22-dimensional space of divisor classes. In Kond\=o's lattice construction
\cite{kondo2006}, one positive direction is glued to a negative-definite coinvariant lattice.
This positive direction gives the invariant polarization of the full group.
We make this gluing explicit and choose an integral basis that can later be compared
with the intersection matrix of curves. Uniqueness of the supersingular K3 surface
of Artin invariant 1 alone does not identify the coordinate $M_{20}$ with a specified
$M_{20}$ in the lattice. We prove this identification separately in the next section.

\subsection{ATLAS generators and Golay--Niemeier coordinates}

Take 24 negative roots satisfying $(x_i,x_j)=-2\delta_{ij}$, and extend the faithful
22-point ATLAS action \cite{atlas-p22} to the following 24-point action fixing $x_1,x_2$:
\begin{equation}\label{eq:m22-permutation-generators}
\begin{aligned}
\alpha={}&(3\,15)(4\,10)(5\,18)(6\,14)(8\,24)(9\,19)(11\,12)(13\,16),\\
\beta={}&(3\,24\,5\,23)(4\,20\,6\,15)(7\,14)(8\,13\,9\,17)
          (10\,16\,22\,12)(19\,21).
\end{aligned}
\end{equation}
An extended binary Golay code $C\subset\F_2^{24}$ compatible with this labeling is generated by the following twelve codewords:
{\scriptsize
\[
\begin{array}{ll}
E_0=\{1,2,13,14,19,20,22,24\},&
D_1=\{3,13,14,16,18,22,23,24\},\\
D_2=\{4,13,14,15,16,19,20,23\},&
D_3=\{5,13,16,17,18,20,21,23\},\\
D_4=\{6,16,19,20,21,22,23,24\},&
D_5=\{7,13,14,17,19,21,23,24\},\\
D_6=\{8,15,16,17,18,19,23,24\},&
D_7=\{9,13,14,15,16,17,18,19,20,21,22,24\},\\
D_8=\{10,13,15,17,20,22,23,24\},&
D_9=\{11,14,17,18,19,20,22,23\},\\
D_{10}=\{12,14,15,16,17,21,22,23\},&
\Omega=\{1,3,4,5,7,9,10,13\}.
\end{array}
\]
}
The space spanned by their indicator vectors is self-dual of dimension 12, with weight enumerator
\[
  1+759t^8+2576t^{12}+759t^{16}+t^{24}
\]
and $\alpha,\beta$ preserve $C$. Consequently,
\[
 N=\left\{\frac12\sum_{i=1}^{24}z_ix_i\ \middle|\
 z_i\in\mathbf Z,\ (z_i\bmod2)_{i=1}^{24}\in C\right\}
\]
is the negative-definite Niemeier lattice of type $A_1^{24}$, and
\eqref{eq:m22-permutation-generators} acts on $N$
\cite[\S2.3]{kondo2006}.

\subsection{The coinvariant lattice, a discriminant element, and gluing}

Let $G=\langle\alpha,\beta\rangle\cong M_{22}$ and put $K=N_G=(N^G)^\perp$.
Since the orbit decomposition is $[1,1,22]$, we have
\[
K=\left\{\frac12\sum_{i=3}^{24}z_ix_i\ \middle|\
(0,0,\bar z_3,\ldots,\bar z_{24})\in C,\
\sum_{i=3}^{24}z_i=0\right\}.
\]
The following 21 vectors form an integral basis of $K$:
\begin{equation}\label{eq:k-basis}
\begin{aligned}
k_i&=\frac12\left(\sum_{j\in D_i}x_j-|D_i|x_{24}\right)
        &&(1\le i\le10),\\
k_{11}&=x_{13}-x_{24},\quad\ldots,\quad k_{21}=x_{23}-x_{24}.
\end{aligned}
\end{equation}
Indeed, the first two coordinates of $E_0,\Omega$ are $(1,1),(1,0)$, so the space $C_{00}$
of codewords whose first two coordinates vanish has dimension 10.
The coordinates $3,\ldots,12$, each occurring in only one $D_i$, show that
$D_1,\ldots,D_{10}$ form a basis of this space.
Using $f_j=x_j-x_{24}$ ($3\le j\le23$) as a basis of the integral lattice of coordinate sum zero,
we can write $2k_i$ as
\[
 f_{i+2}+\sum_{j\in D_i\cap\{13,\ldots,23\}}f_j\quad(1\le i\le10),
\]
while the remaining eleven doubled vectors $2k_{11},\ldots,2k_{21}$ are
$2f_{13},\ldots,2f_{23}$. Thus they generate precisely the inverse image of the parity conditions
specified by $C_{00}$. Their coefficient matrix in the $f_j$ basis has diagonal blocks
$I_{10},2I_{11}$, so these 21 vectors are independent.
Since the Gram determinant of the lattice $A_{21}$ of coordinate sum zero
with respect to the standard Euclidean inner product is 22, we obtain
\[
 \det K=\left(-\frac12\right)^{21}(2^{11})^2\,22=-44.
\]
Let $Q_K$ be the Gram matrix in this basis. The lattice $K$ also contains no
$(-2)$-vectors. Indeed, all the roots of $N(A_1^{24})$ are $\pm x_i$.
On the other hand, $N^G$ contains $x_1,x_2$ and $s=x_3+\cdots+x_{24}$.
The roots $\pm x_1,\pm x_2$ are not orthogonal to $x_1,x_2$, respectively,
and $\pm x_i$ for $i\ge3$ are not orthogonal to $s$.
Hence no root belongs to $K=(N^G)^\perp$
\cite[proof of Lem.~3.2]{kondo2006}. Furthermore,
\begin{equation}\label{eq:theta-explicit}
\theta=\frac14\left[
-5\sum_{i=3}^{24}x_i+
22(x_3+x_4+x_5+x_7+x_9+x_{10}-x_{13})\right]\in K^*
\end{equation}
represents an element of order 4 in $K^*/K$, and
\[
 \theta^2=-\frac{1419}{4}\equiv\frac54\pmod{2\mathbf Z}.
\]
Writing $\theta=\sum c_i k_i$ in the basis \eqref{eq:k-basis}, we have
{\small
\begin{equation}\label{eq:theta-k-coordinates}
\begin{split}
c={}&(17/2,17/2,17/2,-5/2,17/2,-5/2,17/2,17/2,-5/2,-5/2,\\
&-129/4,-63/4,-23/2,-29/2,-29/2,-23/2,\\
&-41/4,-63/4,-23/2,-41/4,-35/2)^t .
\end{split}
\end{equation}
}

Take $h\perp K$ with $h^2=44$, and put $s_0=h/4+\theta$. The gluing in
Kond\=o's Case~1 is
\begin{equation}\label{eq:ns-gluing}
 S=(\mathbf Zh\oplus K)+\mathbf Zs_0,\qquad
 \mathcal B=(s_0,k_1,\ldots,k_{21})
\end{equation}
In this basis, $S$ is an even lattice of signature $(1,21)$ satisfying
\[
 \det S=-121,\qquad S^*/S\cong(\mathbf Z/11\mathbf Z)^2,\qquad
 q_S\cong(-10/11)\oplus(-10/11)
\]
Thus $S$ is the N\'eron--Severi lattice of a supersingular K3 surface
of Artin invariant 1 in characteristic 11 \cite[Lem.~3.2, Case~1]{kondo2006}.
The full matrix $Q_S$ is given in Appendix~\ref{app:ns-gram}.

\subsection{From the lattice action to automorphisms}

For $g\in\{\alpha,\beta\}$, let $R_g$ be the integral matrix induced by
$x_i\mapsto x_{g(i)}$ on $(k_1,\ldots,k_{21})$.
For the column vector $c$ in \eqref{eq:theta-k-coordinates}, we have
\[
 \delta_g=R_gc-c\in\mathbf Z^{21}.
\]
With the column-vector convention, the action matrix in the basis $\mathcal B$ is
\begin{equation}\label{eq:action-block-matrix}
\boxed{\quad
A_g=
\begin{pmatrix}
1&0\\
\delta_g&R_g
\end{pmatrix}\in\GL_{22}(\mathbf Z).
\quad}
\end{equation}
Indeed, $g(s_0)=h/4+g(\theta)=s_0+(R_gc-c)$.
All entries of $A_\alpha$ and $A_\beta$ are listed in
Appendices~\ref{app:ns-action-alpha} and~\ref{app:ns-action-beta}, respectively.

\begin{theorem}\label{thm:explicit-m22-action}
The two matrices in \eqref{eq:action-block-matrix} are integral isometries preserving $Q_S$
and acting trivially on $S^*/S$. They generate a faithful copy of $M_{22}$,
and their common fixed lattice is $S^{M_{22}}=\mathbf Zh$. In the basis $\mathcal B$,
\begin{equation}\label{eq:h-coordinates}
\begin{split}
h={}&(4,-34,-34,-34,10,-34,10,-34,-34,10,10,129,63,46,\\
&58,58,46,41,63,46,41,70)^t,\qquad h^2=44.
\end{split}
\end{equation}
After a suitable Weyl conjugation (equivalently, for a suitable marking),
$A_\alpha,A_\beta$ are induced by unique automorphisms $a,b$ of the unique
supersingular K3 surface $X$ of Artin invariant 1 over $k=\overline{\F}_{11}$.
The group $\langle a,b\rangle$ gives a faithful symplectic $M_{22}$-action.
\end{theorem}

\begin{proof}
We first obtain an isometric action from the code and the gluing. We then use the absence of roots
in $h^\perp$ to choose an invariant ample cone and apply the crystalline Torelli theorem.
Let $Z$ be the $22\times21$ matrix whose columns are the coefficients of $2k_i$
in $(x_3,\ldots,x_{24})$. Then $Q_K=-Z^tZ/2$.
For each permutation matrix $P_g$, solve $ZR_g=P_gZ$ and compute $\delta_g=R_gc-c$.
This gives
\[
A_g^tQ_SA_g=Q_S,\qquad
(A_g-I)Q_S^{-1}\in\operatorname{Mat}_{22}(\mathbf Z)
\]
The latter condition is equivalent to the triviality of the action of $A_g$ on the discriminant group $S^*/S$.
This triviality can also be explained by the gluing. Since $K$ and $N^G$ are primitive
orthogonal complements in the unimodular lattice $N$, their discriminant groups are
identified with opposite discriminant forms. The group $G$ fixes $N^G$ pointwise
and therefore also acts trivially on $K^*/K$. Since it fixes $h$ as well, the action
induces a trivial action on the discriminant group of the overlattice $S$ of $\mathbf Zh\oplus K$.
The integral matrix condition above checks this principle in the chosen basis.
Similarly, direct matrix multiplication verifies
\[
\begin{gathered}
A_\alpha^2=A_\beta^4=(A_\alpha A_\beta)^{11}
=(A_\alpha A_\beta^2)^5=I,\\
[A_\alpha,A_\beta A_\alpha A_\beta]^3
=(A_\alpha A_\beta A_\alpha A_\beta A_\alpha A_\beta^{-1})^5=I
\end{gathered}
\]
These are the relations in the presentation \eqref{eq:presentation}.
The action is induced by the faithful permutation action on 22 points and is nontrivial,
so simplicity of $M_{22}$ implies that it is faithful.
The space $N\otimes\mathbf Q$ is the direct sum of its invariant subspace and its orthogonal complement,
and $K\otimes\mathbf Q$ has no invariant vectors. Thus $(S\otimes\mathbf Q)^{M_{22}}=\mathbf Qh$.
The coordinates in \eqref{eq:h-coordinates} have greatest common divisor 1,
so $h$ is primitive and the integral invariant lattice is $\mathbf Zh$.

The geometric step requires care. If $r=ms_0+k\in S$ with $m\in\mathbf Z,k\in K$,
then $(r,h)=11m$, so $S\cap h^\perp=K$. Since $K$ contains no
$(-2)$-vectors, $h$ lies on no root hyperplane. The Weyl chamber containing $h$
is therefore $M_{22}$-invariant. First choose the sign of the marking so that $h$
belongs to the component of the positive cone containing the ample cone.
Within this component, use an element $w$ of the Weyl group to move this chamber
to the ample chamber, and consider $wA_gw^{-1}$. Equivalently, absorb $w$ into the marking
from the outset. For each root reflection $s_r(y)=y+(y,r)r$, we have
$s_r(y)-y\in S$ for $y\in S^*$, so the Weyl group also acts trivially on $S^*/S$.
The action on the discriminant group thus remains trivial after Weyl conjugation,
and the characteristic subspace of the supersingular K3 crystal is preserved.
Here the Artin invariant is 1, so the crystalline Torelli theorem proved by Ogus
for $\sigma\le2$ realizes these isometries as unique automorphisms preserving the ample cone
\cite[proof following (7.15), pp.~83--84]{ogus1979}.
By uniqueness of the supersingular K3 surface of Artin invariant 1,
as stated in Corollary~7.14 of the same paper, this action can be regarded as an action on our surface $X$.
Kond\=o's proof \cite[Thm.~3.1]{kondo2006} uses Ogus's later general crystalline Torelli theorem
\cite{ogus1983}. Since pullback is contravariant, we associate $A_g$ with pushforward:
setting $F_g^*=A_{g^{-1}}$ makes $g\mapsto F_g$ a group homomorphism.
Finally, the action of $M_{22}$ on $H^0(X,\Omega_X^2)$ is a one-dimensional character,
which is trivial because $M_{22}$ is perfect. Hence the action is symplectic
\cite[Cor.~3.3]{kondo2006}.
\end{proof}

\subsection{The obstruction to a linear action on the degree-8 model}

In particular, since $S^{M_{22}}=\mathbf Zh$, an invariant integral polarization $L$
must satisfy $L=nh$, and hence
\[
 L^2=44n^2\qquad(n\in\mathbf Z)
\]
The hyperplane class of self-intersection 8 does not satisfy this condition.
Therefore the full $M_{22}$-action cannot be realized by projective linear
transformations in $\PGL_6$ preserving \eqref{eq:k3-main}.
Likewise, since there is no nonzero invariant isotropic class, there is no
genus-one fibration preserved by this full $M_{22}$.

\section{A marking by curves and the coordinate action}
\label{sec:rational-coordinate-realization}
\subsection{Degree-eight classes in the lattice}
We fix the subgroup to be compared with the coordinate $M_{20}$ subgroup.
Let $K_{20}\cong M_{20}$ be the pointwise stabilizer of the labels 3 and 4 in the
22-point action \eqref{eq:m22-permutation-generators}.
Appendix~\ref{app:degree-eight-classes} gives generating words for this subgroup
and a basis $(L,V,W)$ of its fixed lattice.

\begin{lemma}[Finite lattice computation for degree-eight classes]\label{lem:degree-eight-lattice}
The lattice $S^{K_{20}}$ has rank 3 and the Gram matrix given in
Appendix~\ref{app:degree-eight-classes}.
Its primitive classes $H_-=2L+38V+5W$ and $H_+=2L+44V+5W$ satisfy
\[
 H_-^2=H_+^2=8,\qquad (H_-,H_+)=80,\qquad H_-+H_+=2h
\]
If $D=A_\alpha H_-$ and $\varrho=(D-H_-)/3$, then
\[
 D^2=8,\quad(H_-,D)=44,\quad\varrho^2=-8,\quad
 (H_-,\varrho)=12,\quad A_\alpha\varrho=-\varrho.
\]
Moreover, $\langle K_{20},A_\alpha\rangle=M_{22}$.
\end{lemma}
\begin{proof}
The inputs are the integral vectors in the appendix, $Q_S$, and the permutations
$\alpha,\beta$. We compute the fixed lattice by taking the integral kernel of the
equations given by the generating matrices of $K_{20}$, and verify saturation by
checking that the greatest common divisor of the maximal minors of the basis
matrix is 1. The intersection numbers are products computed using $Q_S$.
The generated group has order 443,520, as computed in the faithful 22-point
permutation action. These are computations in integral linear algebra and finite
permutation groups.
\end{proof}

At this stage, $H_-$ is an element of an abstract lattice. Identifying $H_-$ with
the actual hyperplane class $H$ requires an integral basis of $\NS(X_8)$.
The lattice spanned by the conics is missing two directions, which we supply
using graph curves on a Kummer model.

\subsection{The Kummer model and two graph curves}
\begin{proposition}[The correspondence with a double Kummer model]\label{prop:double-kummer-bridge}
Let
\[
 \mathcal K:\quad
 Z^2=U(U-1)(U-(6+8\iota))V(V-1)(V-6)
\]
For the polynomials $P_1,\ldots,P_5,Q_1,\ldots,Q_5,R\in
\F_{121}[U,V]$ given in the electronic appendix, the map
\[
 W_+(U,V,Z)=[P_1+ZQ_1:\cdots:P_5+ZQ_5:R]
\]
is a birational map between dense open subsets of $\mathcal K$ and $X_8$.
Changing the sign of $Z$ gives $W_-$, corresponding to the covering involution.
The images of $G_\phi,G_{j\phi}$ are $\Gamma_\phi,\Gamma_{j\phi}$, respectively.
\end{proposition}

\begin{proof}
In addition to substituting into the defining equations, we recover the
generators of the function field from the image.
The right-hand side of the equation for $\mathcal K$ vanishes to odd order along
$U=0$, so it is not a square, and $k(\mathcal K)=k(U,V)(Z)$ is a quadratic
extension of $k(U,V)$. Taking $P_i,Q_i,R$ from the electronic appendix as inputs
and replacing $Z^2$ by the right-hand side of the equation for $\mathcal K$
gives $q_r(W_+)=0$ ($1\le r\le3$).
The four homogeneous forms $A_r,B_r,A_c,B_c$ of degree 5 in the electronic
appendix also satisfy
\[
 U=-\frac{A_r(W_+)}{B_r(W_+)},\qquad
 V=-\frac{A_c(W_+)}{B_c(W_+)}
\]
with nonzero denominators in the function field. The image therefore has
dimension 2 and is dense in $X_8$. At least one $Q_i$ is nonzero, and we recover
\[
 Z=\frac{R\,W_+^*(x_i/x_6)-P_i}{Q_i}
\]
Thus the image of $W_+^*:k(X_8)\hookrightarrow k(\mathcal K)$ contains all of
$U,V,Z$, so this embedding is an isomorphism.
The map $W_-$ is the composite of $W_+$ with $Z\mapsto-Z$.
The images of the graphs are identified by substituting
\eqref{eq:frobenius-isogeny-explicit} below.
Appendix~\ref{app:computational-materials} describes the procedure for checking
these polynomial identities.
\end{proof}

To use this birational correspondence on smooth surfaces, we recall the
following standard fact.
\begin{lemma}\label{lem:k3-birational-isomorphism}
A birational map between smooth projective K3 surfaces extends to an isomorphism.
\end{lemma}
\begin{proof}
Resolution of birational maps of surfaces and factorization of birational
morphisms into point blowups
\cite[Lemmas~54.17.1--54.17.2]{stacks-surfaces} give a resolution
$Y\xleftarrow{p}W\xrightarrow{q}Z$ of the map.
Choose one for which the number of blowups in $p$ is minimal. If this number is
positive, let $E$ be the last exceptional curve.
If $q$ contracts $E$, then $q$ descends along the contraction
\cite[Lemma~54.16.1]{stacks-contraction}, contradicting minimality.
Thus $q$ does not contract $E$.
Since $K_Z=0$, the divisor $K_W$ is linearly equivalent to an effective
$q$-exceptional divisor, and $E$ is not one of its components.
It follows that $K_W\cdot E\ge0$. However, $E^2=-1$ and the adjunction formula
give $K_W\cdot E=-1$, a contradiction.
The original map is therefore a morphism. Applying the same argument to its
inverse proves that it is an isomorphism.
\end{proof}

The degrees of inseparable maps enter the intersection numbers of the graph
curves, so we compute the length of their intersection scheme.
Over $\F_{121}=\F_{11}(\iota)$, set
\[
 E_r:y^2=U(U-1)(U-(6+8\iota)),\qquad
 E_c:Y^2=V(V-1)(V-6)
\]
and put $\Xi=U^{11}-(6+3\iota)$. Coefficient identities show that
\begin{equation}\label{eq:frobenius-isogeny-explicit}
 \phi:E_r\longrightarrow E_c,\qquad
 V=4\iota(\Xi+6\iota-\Xi^{-1}),\qquad
 Y=(1+\iota)\frac{-1-\Xi^2}{\Xi^2}y^{11}
\end{equation}
is the composite of the relative Frobenius of degree 11 and an isogeny of
separable degree 2; thus $\deg\phi=22$.
The equality $Y^2=V(V-1)(V-6)$ is an identity obtained by substitution.
At the apparent pole $\Xi=0$, the map extends regularly after rewriting it in
projective coordinates. The map remaining after the relative Frobenius sends
the origin to the origin and has degree 2, as seen from the polar divisor of
$V$. It is therefore an isogeny of elliptic curves, and the composite
$\phi$ has total degree $11\cdot2=22$.
For $j(V,Y)=(1-V,\iota Y)$, direct substitution gives $j^2=[-1]$.
The differential of $1-j$ is $1-\iota\ne0$, so this map is separable, and
$\ker(1-j)=\{O,(6,0)\}$ gives $\deg(1-j)=2$.
The intersection scheme of the two graph curves $G_\phi,G_{j\phi}$ on the
abelian surface $E_r\times E_c$ is
\[
 \ker((1-j)\phi),\qquad
 G_\phi\cdot G_{j\phi}=\operatorname{length}\ker((1-j)\phi)=44
\]
This length includes the multiplicity contributed by the inseparable part.

Evaluating at all four points of $E_r[2]$ shows that the only blowup centers
common to the two graphs are the two points corresponding to
$O,(6+8\iota,0)$. Each branch has multiplicity 1, so blowing up the sixteen
$2$-torsion points subtracts $1\cdot1$ from the intersection number at each
common center. The intersection number after the blowups is therefore
$44-2=42$. Applying the projection formula to the degree-two quotient map by
the lifted involution gives
\begin{equation}\label{eq:frobenius-graph-intersection-21}
 \boxed{\ \Gamma_\phi\cdot\Gamma_{j\phi}=\frac{44-2}{2}=21\ }.
\end{equation}

We can also check locally that these two curves are smooth rational curves.
Each elliptic graph is isomorphic to $E_r$, and its quotient by the restricted
involution $(U,y)\mapsto(U,-y)$ is $\mathbf P^1_U$.
At a 2-torsion point, choose local coordinates on the source and target elliptic
curves that are anti-invariant under inversion. Let $a$ be the source
coordinate, and let $b$ be the target coordinate minus the expression defining
the graph. The involution is then $(a,b)\mapsto(-a,-b)$ and the graph is $b=0$.
Putting $r=a^2,\sigma=ab,t=b^2$, the completed local ring of the quotient and
the ideal of the graph image are
\[
 k[[r,\sigma,t]]/(rt-\sigma^2),\qquad (\sigma,t).
\]
In the $r$-chart, write $\sigma=ru,t=rv$. The resolution is $v=u^2$, and the
strict transform is $u=v=0$ (with free coordinate $r$), so it is smooth and
meets the exceptional curve transversely. Away from these points, the quotient
is \'etale. Since the characteristic is not 2, the minimal resolution of the
quotient of an abelian surface by inversion is a K3 surface
\cite[Ch.~1, \S1]{huybrechts2016}.
The birational map between this Kummer surface and $X_8$ in
Proposition~\ref{prop:double-kummer-bridge} therefore extends to an isomorphism
by Lemma~\ref{lem:k3-birational-isomorphism}.
This identifies the two curves with smooth rational curves
$\Gamma_\phi,\Gamma_{j\phi}$ on $X_8$.
Finally, $G_\phi^2=G_{j\phi}^2=0$, and each graph passes simply through four
$2$-torsion points, so its self-intersection after the blowups is $-4$.
The projection formula for the degree-two quotient map gives
\begin{equation}\label{eq:frobenius-graph-self-minus2}
 \Gamma_\phi^2=\Gamma_{j\phi}^2=-2.
\end{equation}
Thus the last block of this intersection matrix is
$\bigl(\begin{smallmatrix}-2&21\\21&-2\end{smallmatrix}\bigr)$.

\subsection{An integral marking by 22 curves}
Write $C_0,\ldots,C_{175}$ for the 176 conics in the electronic appendix.
Each curve is specified by three linear forms defining a plane and one
quadratic form on that plane. Choose the following 20 curves in the indicated
order, and write $\mathcal C$ for the tuple obtained by adjoining
$\Gamma_\phi,\Gamma_{j\phi}$ at the end:
\begin{equation}\label{eq:selected-conic-indices}
\begin{aligned}
 &\bigl(C_{29},C_{45},C_{43},C_3,C_{26},C_5,C_{13},C_7,C_{28},C_9,\\
 &\quad C_{10},C_{11},C_{12},C_{14},C_{15},C_{17},C_{20},C_{22},C_{24},C_{16}\bigr).
\end{aligned}
\end{equation}
\begin{lemma}[Finite computation of the curve basis and marking]\label{lem:curve-marking}
The intersection matrix of $\mathcal C$ is $Q_{\mathcal C}$ in
Appendix~\ref{app:curve-gram}, and $\det Q_{\mathcal C}=-121$.
The integral matrix $T$ in the electronic appendix satisfies
\[
 \det T=1,\qquad T^tQ_ST=Q_{\mathcal C},\qquad T[H]_{\mathcal C}=H_-
\]
Here $T$ changes coordinates from the curve basis to the lattice basis
$\mathcal B$. Under this marking, the action of the coordinate subgroup
$\langle E,\mathsf A,\mathsf B\rangle$ on $\NS$ coincides with $K_{20}$.
\end{lemma}
\begin{proof}
The inputs are the equations of the conics, the Kummer correspondence, the
equations of the two graphs, and $Q_S$.
Restricting the curve equations and computing intersection multiplicities
gives $Q_{\mathcal C}$. Its last $2\times2$ block is given by
\eqref{eq:frobenius-graph-intersection-21} and
\eqref{eq:frobenius-graph-self-minus2}, which have already been established.
Comparing its determinant with $\det\NS(X_8)=-121$ from
Theorem~\ref{thm:k3-degree8} shows that the square of the index of the lattice
spanned by $\mathcal C$ is 1. Hence $\mathcal C$ is an integral basis.

For the matrix $T$ from this basis to $S$, the three displayed equalities are
checked by integer arithmetic. We first compute the action of the coordinate
$M_{20}$ subgroup as a permutation action on the 176 conics.
The lattice spanned by the conics has rank 20, so this alone does not determine
the action on all of $\NS$. The sum of the 20 selected conics has positive
self-intersection, and their span has signature $(1,19)$.
Thus, after fixing the 20 known intersection numbers of a class, the remaining
freedom lies in a negative definite two-dimensional space. Prescribing its
self-intersection reduces the problem to finding integral points on a bounded
ellipse. For the images of the two graphs, the conditions of having the known
intersection numbers, self-intersection $-2$, and integral coordinates leave
exactly one candidate for each image under each generator.
Conjugating the resulting 22-dimensional matrices by $T$ gives the
corresponding lattice matrices in $K_{20}$.
The inputs to the enumeration, search bounds, candidate counts, and resulting
extension matrices are included in the supplementary data listed in
Appendix~\ref{app:computational-materials}.
\end{proof}

\subsection{Coefficient identities for the involution and its full lattice action}
To realize the lattice involution $A_\alpha$ in coordinates, we first show that
the candidate expression defines an automorphism, and then show that its
action on all of $\NS$ agrees with $A_\alpha$.
This order of proof avoids assuming the regularity of the candidate on the
basis of an unverified lattice identification.

Put $\mathcal R=k_2[x_1,\ldots,x_6]/(q_1,q_2,q_3)$.
Each relation is monic in one of $x_1^2,x_2^2,x_3^2$ and does not involve the
other two variables, so
\[
 \mathcal R=\bigoplus_{\epsilon_1,\epsilon_2,\epsilon_3\in\{0,1\}}
 k_2[x_4,x_5,x_6]x_1^{\epsilon_1}x_2^{\epsilon_2}x_3^{\epsilon_3}.
\]
We call this unique remainder expression the standard form.
The Hilbert series of the complete intersection is $(1-t^2)^3/(1-t)^6$,
and $\dim\mathcal R_m=4m^2+2$ for $m\ge1$; in particular,
$\dim\mathcal R_{11}=486$.

\begin{lemma}[Finite computation for the involution]\label{lem:alpha-certificate}
The six components of degree 11 of $F_\alpha$ in the electronic appendix
satisfy, in $\mathcal R$,
\begin{equation}\label{eq:alpha-symbolic-involution}
\begin{gathered}
 q_r(F_\alpha)=0\quad(1\le r\le3),\\
 (F_\alpha)_j(F_\alpha(x))x_6-(F_\alpha)_6(F_\alpha(x))x_j=0
 \quad(1\le j\le5)
\end{gathered}
\end{equation}
and the sixth component of the composite is nonzero.
If $\alpha_X$ denotes the automorphism defined by this expression, then, in
the curve basis,
\[
 \rho_{\NS}(\alpha_X)=T^{-1}A_\alpha T
\]
\end{lemma}
\begin{proof}
First, using the coefficient table of $F_\alpha$ as input, we perform
multiplication and substitution in standard form over the finite field $k_2$.
The computation shows that every coefficient of each left-hand side of
\eqref{eq:alpha-symbolic-involution} is zero and that the sixth component of
the composite is nonzero. Thus $[F_\alpha]$ is its own inverse on the function
field. A smooth K3 surface is minimal, and a birational self-map extends to a
regular automorphism, giving $\alpha_X$.
In particular, $\alpha_X$ induces an integral isometry of $\NS(X)$.

We next use this integral isometry property to determine the full
22-dimensional action. For the images of the 20 selected conics, we extract
their intersection numbers with the selected 20 conics from the computed
intersection table with all 176 conics. Imposing these numbers together with
self-intersection $-2$ leaves one or two candidates for each integral image
class, and 32 tuples in total. Requiring preservation of the pairwise
intersection numbers of the 20 conics leaves a single tuple.
Fixing the intersection numbers with these 20 images and requiring
self-intersection $-2$ and integral coordinates for the images of the two
graphs also leaves a unique candidate for each.
The unique integral isometric extension obtained in this way is
$T^{-1}A_\alpha T$.
The inputs to this finite enumeration, search bounds, candidate counts, and
unique extension matrix are included in the electronic appendix.
Agreement on the rank-20 sublattice alone is not used as agreement on all of
$\NS$.
\end{proof}

\begin{proposition}\label{prop:coordinate-group}
The group $\langle E,\mathsf A,\mathsf B,\alpha_X\rangle$ gives a faithful
symplectic $M_{22}$ action on $X$, and the marking $T$ identifies it with the
lattice action in Section~\ref{sec:explicit-m22-action}.
\end{proposition}
\begin{proof}
Lemmas~\ref{lem:curve-marking} and \ref{lem:alpha-certificate} show that the
image on $\NS$ is $\langle K_{20},A_\alpha\rangle=M_{22}$.
An automorphism of a supersingular K3 surface that acts trivially on $\NS$ is
the identity. Indeed, $\NS$ has rank 22 and its intersection form is
nondegenerate, so the crystalline first Chern class maps
$\NS(X)\otimes W(k)$ onto a submodule of finite index in
$H^2_{\mathrm{cris}}(X/W(k))$.
The latter is free over $W(k)$, so an automorphism acting trivially on $\NS$
also acts trivially on crystalline cohomology. It is therefore the identity by
Ogus's faithfulness theorem \cite[Cor.~2.5]{ogus1979}.
Thus the group generated by the coordinate transformations is itself
isomorphic to $M_{22}$.
Its action on $H^0(X,\Omega_X^2)$ is a one-dimensional character, which is
trivial because $M_{22}$ is perfect.
\end{proof}

\section{An order-five generator and the degree of its expression}
\subsection{The choice of generator and four auxiliary polynomials}
The role of the involution $\alpha_X$ was to establish the coordinate
realization of the full group. We can then choose a different generator.
To obtain a shorter expression, we take
\begin{equation}\label{eq:order5-word}
 g:=\alpha_X\mathsf A^{-1}\mathsf B\alpha_X
\end{equation}
Since $\mathsf A^{-1}\mathsf B$ has order 5, so does $g$.
The matrix of the pushforward is
$g_*=(\alpha_X)_*\mathsf A_*^{-1}\mathsf B_*(\alpha_X)_*$, and the pullback
$g^*$ is its inverse matrix.
Examining the eight $K_{20}$-orbits on $M_{22}\cdot H$ gives
$H\cdot g^*H=44$, and the orbit of $g^*H$ has size 60.
Computing the generated groups in the faithful 22-point action gives
\[
 |\langle\mathsf A,\mathsf B\rangle|=960,\qquad
 |\langle\mathsf A,\mathsf B,g\rangle|=443{,}520
\]
Thus replacing $\alpha_X$ by $g$ still gives the full group $M_{22}$.

We use the following two signed coordinate permutations:
\begin{align*}
 \tau_0(x)&=(x_3,x_2,x_1,x_6,-x_5,x_4),\\
 \tau_1(x)&=(x_3,x_2,x_1,-x_6,-x_5,-x_4).
\end{align*}
Both are involutions and preserve $(q_1,q_2,q_3)$.
For a polynomial $P$, write $\overline P$ for the polynomial obtained by
replacing each coefficient $a+b\iota$ with $a-b\iota$.
The variables are unchanged, so this differs from $P^{11}$.

Using the four homogeneous polynomials $S_1,S_2,S_3,S_5$ of degree 11 in
Appendix~\ref{app:order5-seeds}, we obtain
\begin{equation}\label{eq:order5-four-seeds}
 \boxed{\begin{gathered}
 G_1=S_1-S_1\circ\tau_1,\qquad G_2=S_2-S_2\circ\tau_0,\\
 G_3=S_3+S_3\circ\tau_0,\qquad G_5=S_5+S_5\circ\tau_1,\\
 G_4=\iota\overline{G_1},\qquad G_6=-\overline{G_5},\\
 g[x]=[G_1:G_2:G_3:G_4:G_5:G_6]
 \end{gathered}}
\end{equation}
The four auxiliary polynomials have $57,29,28,43$ terms, respectively, for a
total of 157. Expanding the six components gives $114,58,56,114,83,83$ terms,
respectively, for a total of 508.
Their standard forms have 994 terms in total, so there is also a benefit to
not expanding by the quadratic relations at the outset.
The two auxiliary polynomials used to express the involution $\alpha_X$ have
965 terms in total. Here the expression is shorter because the generator
itself has been replaced by $g$.

\begin{lemma}[Finite computation identifying the generator]\label{lem:g-certificate}
The six components $G$ in \eqref{eq:order5-four-seeds} satisfy $q_r(G)=0$
($1\le r\le3$). If $L=\mathsf A^{-1}\mathsf B$, then
\begin{equation}\label{eq:order5-symbolic-identification}
\begin{aligned}
 &(F_\alpha)_j(G(x))(L F_\alpha(x))_6
 -(F_\alpha)_6(G(x))(L F_\alpha(x))_j=0\\
 &\hspace{35mm}\text{in }\mathcal R_{132}\qquad(1\le j\le5),
\end{aligned}
\end{equation}
and $(F_\alpha)_6(G(x))\ne0$.
\end{lemma}
\begin{proof}
The inputs are the four auxiliary polynomials in the appendix, the coefficient
table of $F_\alpha$, and $L$.
We reconstruct $G$ using \eqref{eq:order5-four-seeds} and perform multiplication
and substitution in the standard form of the quotient ring.
Every coefficient of $q_r(G)\in\mathcal R_{22}$ and of each left-hand side of
\eqref{eq:order5-symbolic-identification} is zero, whereas the specified
component is nonzero.
The coefficients are computed by integer convolution and then reduced modulo
11, so this is an exact coefficient comparison over the finite field.
Agreement at the finitely many points used for interpolation is not used in
place of an identity in the function field.
\end{proof}

\begin{theorem}\label{thm:full-m22-cremona-action}
Equation~\eqref{eq:order5-four-seeds} represents the automorphism
\eqref{eq:order5-word}.
Writing $t_j=x_j/x_6$ on $x_6\ne0$, the rational substitution is
\begin{equation}\label{eq:order5-affine-substitution}
 g^*(t_j)=\frac{G_j(t_1,t_2,t_3,t_4,t_5,1)}
 {G_6(t_1,t_2,t_3,t_4,t_5,1)}\qquad(1\le j\le5)
\end{equation}
Let $C_A,C_B,C_g=G$ be the coordinate expressions for
$\mathsf A,\mathsf B,g$, respectively. If we set
\begin{equation}\label{eq:all-cremona-recursion}
 \Phi_{\varnothing}=x,\qquad
 \Phi_{w\ell}=\operatorname{NF}_{(q_1,q_2,q_3)}
       \bigl(\Phi_w(C_\ell(x))\bigr),\qquad \ell\in\{A,B,g\},
\end{equation}
then $[\Phi_w]$ gives the action of the word $w$.
Since the group is finite, inverses are also positive powers of these
generators, so this rule gives the entire $M_{22}$ action.
\end{theorem}

\begin{proof}
Lemma~\ref{lem:g-certificate} means that
$\alpha_X\circ[G]=L\circ\alpha_X$ on the function field.
Since $\alpha_X^2=1$, we have $[G]=\alpha_X L\alpha_X=g$.
Thus $[G]$ extends regularly over the whole surface and has order 5.
The permutation group computation above shows that
$\mathsf A,\mathsf B,g$ generate the full group $M_{22}$.
Pullback of coordinate ratios is given by
\eqref{eq:order5-affine-substitution}, and
\eqref{eq:all-cremona-recursion} follows because composition of rational maps
is substitution of coordinates.
At common zeros of the homogeneous forms, we use this extension as an
automorphism.
\end{proof}

\subsection{Limits on simplification and the obstruction to monomial expressions}

The degree of a homogeneous coordinate expression has a geometric
interpretation obtained by separating the moving linear system from the
common factor.
\begin{lemma}\label{lem:homogeneous-degree}
Let $f\in\operatorname{Aut}(X)$. The automorphism $f$ can be represented by six
homogeneous forms of degree $m$ if and only if
$H^0(X,\mathcal O_X(mH-f^*H))\ne0$.
\end{lemma}
\begin{proof}
The pullbacks $f^*x_1,\ldots,f^*x_6$ of the coordinate sections generate
$\mathcal O_X(f^*H)$.
If six sections $F_i\in H^0(X,mH)$ define the same projective map, take the
ratio $F_i/f^*x_i$ on the open set where $f^*x_i\ne0$.
These ratios agree on overlaps and glue to a nonzero section
$s\in H^0(X,mH-f^*H)$.
Conversely, multiplying each $f^*x_i$ by such an $s$ gives the required six
sections. The Koszul resolution of the complete intersection shows that
$H^0(\mathbf P^5,\mathcal O(m))\to H^0(X,\mathcal O_X(mH))$ is surjective,
so these sections lift to homogeneous polynomials of degree $m$.
\end{proof}

In particular, $H\cdot g^*H=44$ implies that an expression of degree $m$ must
satisfy $8m-44\ge0$, and hence $m\ge6$.
The following single rank computation suffices to exclude the remaining
lower degrees.

\begin{lemma}[Finite evaluation computation in degree 10]\label{lem:degree-ten}
For the 512 points $P_\nu\in X_8(k_2)$ and their images $g(P_\nu)$ specified
in the electronic appendix, the linear map imposing the necessary conditions
\[
 F_i(P_\nu)g(P_\nu)_j-F_j(P_\nu)g(P_\nu)_i=0
\]
on $F\in\mathcal R_{10}^6$ is injective.
More precisely, choose one nonzero image coordinate at each point and stack
the resulting five equations. The resulting $2560\times2412$ matrix has
rank 2412 over $k_2$.
\end{lemma}
\begin{proof}
The standard monomial basis of $\mathcal R_{10}$ has 402 elements.
We form the matrix by substituting the point coordinates and their images
into this basis, and perform row elimination over $k_2$.
The inputs, the identification of the point permutation, and the rank are
specified in the degree-bound data in
Appendix~\ref{app:computational-materials}.
\end{proof}

\begin{proposition}\label{prop:order5-minimal-degree}
For the fixed degree-eight embedding, the minimum common degree of six
homogeneous polynomials representing $g$ is 11.
\end{proposition}
\begin{proof}
Suppose there is a nonzero expression $F$ of degree $m\le10$.
Since $X$ is geometrically integral, $x_6^{10-m}F$ is nonzero in the coordinate
ring and gives a degree-10 expression for the same map.
Its six components satisfy all the necessary conditions of
Lemma~\ref{lem:degree-ten}, contradicting injectivity.
Any actual expression satisfies the displayed linear conditions even at its
common zeros.
Agreement at finitely many points alone cannot establish the existence of an
expression, but a zero kernel for the necessary conditions establishes
nonexistence. Matrix rank is unchanged by field extension, so this argument
also applies over $k$.
On the other hand, \eqref{eq:order5-four-seeds} gives an expression of degree 11.
\end{proof}

\begin{proposition}\label{prop:monomial-obstruction}
An automorphism $f$ in $M_{22}$ whose components are each a single monomial
in the present six coordinates cannot generate the full group $M_{22}$
together with the coordinate $M_{20}$ subgroup.
\end{proposition}
\begin{proof}
We interpret the monomial condition as normalization of the sign changes.
The full group $\Delta\cong2^5$ of diagonal sign changes acts faithfully on
$X$. Reducing the monomial exponents modulo 2 assigns to each
$\delta\in\Delta$ an element $\delta'\in\Delta$ satisfying
$f\delta=\delta'f$.
Since $f$ is birational, $\delta\mapsto\delta'$ is injective, and hence
surjective by finiteness. Thus $f$ normalizes $\Delta$.

The kernel of the action of $\Delta$ on the regular 2-form is $E\cong2^4$.
The Poincar\'e residue calculation identifies this with the condition that
the product of the signs is 1.
Since the one-dimensional action is unchanged by conjugation, $f$ also
normalizes $E$.
The coordinate $M_{20}$ subgroup normalizes $E$ as well. Thus, if
$\langle M_{20},f\rangle=M_{22}$, then $E$ is a nontrivial proper normal
subgroup of $M_{22}$, contrary to the simplicity of $M_{22}$.
\end{proof}

This obstruction explains the difference from the example of
Brandhorst--Hashimoto. In their case 81c, a degree-eight model with sixteen
singular points admits the quadratic monomial transformation of order 5
\begin{equation}\label{eq:cremona-quad}
[x_1:\cdots:x_6]\longmapsto
[x_3x_4:-x_2x_5:x_1x_2:-\iota x_3x_5:-x_5x_6:-\iota x_2x_3]
\end{equation}
\cite[\S7, (7.11)]{brandhorst-hashimoto2021}.
Its short expression comes from a linear action through six cubic monomial
sections. That model differs from the smooth model considered here, so the
formula cannot be transferred directly.

Our search combined a change of generator, a choice of sections representing
the same map, rewriting into sparse expressions using the quadratic
relations, and reconstruction by symmetry.
We do not claim that 157 is the minimum number of terms.
Nor do we claim that expressions with few terms are impossible if other
linear coordinates or other projective models are allowed.
We can prove that an expression with six monomials is impossible in the
present coordinates and that degree 11 is minimal, but the present search
did not produce an alternative expression with only a few terms.

\begin{remark}
Adding homogeneous elements of the defining ideal to the coordinate polynomials, while preserving their common degree, does not change the induced rational map on the surface. The realization \eqref{eq:cremona-quad} of the automorphism of order 5 is ``good'' in the sense that it is a Cremona transformation of $\mathbf P^5$ whose fifth iterate is the identity as a birational map, and not merely on the surface.
\end{remark}

\section{The complete linear system of the invariant polarization}
We have now determined the full $M_{22}$ action on the surface and its marking on $\NS$.
We first check that the abstract lattice vector $h$ corresponds to an ample class under this marking.
\begin{lemma}\label{lem:h-ample}
The class $T^{-1}h\in\NS(X)$ is ample. We also denote this class by $h$ below.
\end{lemma}
\begin{proof}
Since $H$ is ample, the sum $\sum_{\gamma\in G}\gamma^*H$ for $G=M_{22}$ is ample.
This sum is $G$-invariant, so $S^G=\mathbf Zh$ implies that it is of the form $nh$.
The identities $H_-+H_+=2h$ and $(H_-,H_+)=80$ give $(H,h)=44=h^2$;
intersecting with $h$ therefore yields $n=|G|$.
Thus $|G|h$ is ample, and hence so is $h$.
Here the sum is taken in the integral lattice; we do not divide by $|G|$ in a field of characteristic~11.
\end{proof}

\begin{proposition}\label{prop:h-embedding}
The complete linear system $|h|$ defines a closed embedding $X\hookrightarrow\mathbf P^{23}$ of degree~44.
This embedding is equivariant for a faithful representation $M_{22}\to\PGL_{24}(k)$.
\end{proposition}
\begin{proof}
We use the divisibility of $h$ obtained from the gluing and the absence of roots in $h^\perp$
to exclude the exceptional cases for complete linear systems on K3 surfaces.
Kond\=o's gluing and our Gram matrix give
\begin{equation}\label{eq:h-divisibility}
 h^2=44,\qquad (h,S)=11\mathbf Z,\qquad h^\perp=K
\end{equation}
where $K$ contains no $(-2)$-vectors. By Lemma~\ref{lem:h-ample}, $h$ is ample.
Since the characteristic~11 is odd, we can apply the criteria for complete linear systems
collected by Shimada--Zhang
\cite[\S3, Props.~3.3--3.5]{shimada-zhang2007}.
These are based on Nikulin's description of linear systems \cite[Prop.~0.1]{nikulin1991}
and Saint-Donat's theory of projective models \cite{saint-donat1974}.
By \eqref{eq:h-divisibility}, there is no class with $u^2=0$ and $(h,u)=1,2$,
and the exceptional case $h=2b$, $b^2=2$ also contradicts $h^2=44$.
Thus $|h|$ is base-point-free and birational.
The dimension formula in the same description gives $h^0(X,h)=2+h^2/2=24$.
Together with $H^0(X,-h)=0$, Riemann--Roch then gives $H^1(X,\mathcal O_X(h))=0$.
The criteria also show that the image is normal and that the curves contracted by the birational morphism
correspond to roots in $h^\perp$.
Since there are no such roots, the morphism is finite and birational, and normality makes it an isomorphism onto its image. Hence
\begin{equation}\label{eq:genus23-embedding}
 \Phi_{|h|}:X\hookrightarrow\mathbf P^{23},\qquad
 h^0(X,h)=24,\qquad \deg\Phi_{|h|}(X)=44
\end{equation}
is a closed embedding.

Since $M_{22}$ fixes $h$, passing to projective transformations removes the scalar ambiguity
in the isomorphisms $g^*\mathcal O_X(h)\simeq\mathcal O_X(h)$ and gives a faithful projective representation and an equivariant embedding
\begin{equation}\label{eq:geometric-24-projective-representation}
 M_{22}\longrightarrow\PGL\!\left(H^0(X,h)^\vee\right)\cong\PGL_{24}(k),
 \qquad X\hookrightarrow\mathbf P^{23}.
\end{equation}
The projective kernel fixes every point of $X$ and is therefore trivial, proving faithfulness.
\end{proof}

This construction establishes the existence of a projective model with 24 coordinates equivariant for the full group $M_{22}$.
It does not give an explicit model with coefficients: a basis of the 24-dimensional space $H^0(X,h)$
and the $24\times24$ matrices of $A_\alpha,A_\beta$ have not been computed.
Identifying the resulting projective representation with either of the ATLAS
representations $24a,24b$ in the next section requires, at a minimum,
checking absolute irreducibility and determining the projective multiplier.
These identifications are not among the conclusions of this paper.

\section{24-dimensional modular representations in characteristic 11}\label{sec:modular-representations}
In this section we consider projective representations of the finite group independently of the geometric 24-dimensional space.
Here a projective representation means a homomorphism $M_{22}\to\PGL_{24}$, not a projective module.

\begin{theorem}\label{thm:main}
The group $M_{22}$ has a faithful 24-dimensional absolutely irreducible projective representation
defined already over $k_2$. However, $M_{22}$ has no 24-dimensional absolutely irreducible linear
representation over $k$. If absolute irreducibility is not required, there is also a faithful 24-dimensional linear representation over $\F_{11}$.
\end{theorem}

The existence results are summarized below.
\begin{center}
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{0.98\textwidth}{>{\raggedright\arraybackslash}p{37mm}
  >{\centering\arraybackslash}p{15mm}
  >{\centering\arraybackslash}p{11mm}>{\raggedright\arraybackslash}X}
\toprule
Representation & Field & Exists & Reason \\
\midrule
Linear (possibly reducible) & $\F_{11}$ & Yes & 22-point permutation representation $\oplus\,1^{\oplus2}$ \\
Linear (absolutely irreducible) & $\overline{\F}_{11}$ & No & No irreducible Brauer degree is 24 \\
Projective (absolutely irreducible) & $\F_{121}$ & Yes & Representations $24a,24b$ of $12.M_{22}$ \\
Projective (absolutely irreducible) & $\F_{11}$ & No & The multiplier has order at most 2, and neither $M_{22}$ nor $2.M_{22}$ has an irreducible representation of degree 24 \\
\bottomrule
\end{tabularx}
\end{center}

\subsection{Projective representations from the Schur cover}

The ATLAS records the Schur multiplier of $M_{22}$ as the cyclic group $C_{12}$ and its full cover as
\[
  1\longrightarrow Z\cong C_{12}\longrightarrow
  \widetilde G=12.M_{22}\xrightarrow{\pi}M_{22}\longrightarrow1
\]
\cite{atlas-m22}\cite[\S2]{jansen2005}. Moreover, $\widetilde G$ has a 24-dimensional absolutely irreducible representation
\[
  \rho:\widetilde G\longrightarrow\GL_{24}(\F_{121}).
\]
The individual ATLAS record explicitly specifies dimension~24, coefficient field
$\F_{121}$ and characteristic~11, and records a projective presentation, a semi-presentation and absolute irreducibility
\cite{atlas-24a}. The occurrence of this degree in characteristic~11 also agrees with
Jansen's table of minimal faithful degrees \cite[Table~1, p.~123]{jansen2005}.

For every $z\in Z$, the matrix $\rho(z)$ commutes with
$\rho(\widetilde G)$. Absolute irreducibility and Schur's lemma give
\[
  \rho(z)=\lambda(z)I_{24}\qquad(z\in Z).
\]
Thus, choosing a lift $\widetilde g$ of $g\in M_{22}$ and setting
\[
  \bar\rho(g)=[\rho(\widetilde g)]\in\PGL_{24}(\F_{121})
\]
defines a homomorphism independent of the lift.

The matrix $A$ displayed below is not scalar, so $\bar\rho$ is nontrivial.
Since $M_{22}$ is a nonabelian simple group, $\ker\bar\rho\lhd M_{22}$ is trivial, and $\bar\rho$ is faithful.
A subspace invariant under the projective image is invariant under every scalar lift,
and hence under $\rho(\widetilde G)$; thus $\bar\rho$ is absolutely irreducible.

The matrix calculation also shows that a generator of $Z$ acts as a scalar of order~12.
Hence $\lambda:Z\to\F_{121}^{\times}$ is faithful. If $\bar\rho$ lifted to an ordinary linear representation
$\sigma:M_{22}\to\GL_{24}(\F_{121})$, then for each $x\in12.M_{22}$ there would be a scalar $c(x)$ such that
$\rho(x)=c(x)\sigma(\pi(x))$. Since both representations are homomorphisms,
$c:12.M_{22}\to\F_{121}^{\times}$ would be a one-dimensional character. But the universal central extension
$12.M_{22}$ of a nonabelian simple group is perfect \cite[Lemma~6.9.2]{weibel1994}, so $c=1$.
The center would then act trivially, contradicting the faithfulness of $\lambda$.
Thus this is a projective representation that does not lift to a linear representation.

\subsection{Explicit generating matrices}

\subsubsection{The coefficient field and matrices}

Take the coefficient field to be
\[
  \F_{121}=\F_{11}[z]/(z^2+7z+2).
\]
A root $z$ of the Conway polynomial $X^2+7X+2$ generates $\F_{121}^{\times}$,
and $\ord(z)=120$ \cite{luebeck-conway}. Let $A,B$ be the standard generating matrices of the ATLAS representation $24a$.
All entries are displayed in mathematical notation in Appendix~\ref{app:matrix-a} and Appendix~\ref{app:matrix-b}.

\subsubsection{Defining relations}

The standard ATLAS presentation is
\begin{equation}\label{eq:presentation}
M_{22}=\left\langle a,b\ \middle|\
a^2=b^4=(ab)^{11}=(ab^2)^5=[a,bab]^3=
(ababab^{-1})^5=1\right\rangle,
\end{equation}
where $[x,y]=x^{-1}y^{-1}xy$ \cite{atlas-m22}.
Matrix multiplication over $\F_{121}$ gives the following values.

\begin{center}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{lll}
\toprule
Word & Value in $\GL_{24}(\F_{121})$ & Order of the scalar \\
\midrule
$A^2$ & $I_{24}$ & 1 \\
$B^4$ & $I_{24}$ & 1 \\
$(AB)^{11}$ & $z^{40}I_{24}$ & 3 \\
$(AB^2)^5$ & $I_{24}$ & 1 \\
$[A,BAB]^3$ & $z^{60}I_{24}=-I_{24}$ & 2 \\
$(ABABAB^{-1})^5$ & $z^{70}I_{24}$ & 12 \\
\bottomrule
\end{tabular}
\end{center}

Since all these values are scalar, $[A],[B]\in\PGL_{24}(\F_{121})$ satisfy every relation in \eqref{eq:presentation}.
Consequently,
\[
  a\longmapsto[A],\qquad b\longmapsto[B]
\]
explicitly defines a 24-dimensional projective representation of $M_{22}$.
In particular, $120/\gcd(120,70)=12$, so $z^{70}$ has order~12 and the center of the Schur cover is represented faithfully by scalars.
This also agrees with the projective presentation relations in the ATLAS \cite{atlas-24a}.

\subsection{Comparison with linear representations}

\subsubsection{The absolutely irreducible case}

The irreducible Brauer degrees of $M_{22}$ in characteristic~11 are
\[
  1,\ 20,\ 45,\ 45,\ 55,\ 99,\ 154,\ 190,\ 231,\ 385.
\]
In the decomposition matrices of CTblLib/Modular Atlas, the principal block gives
$1,20,45,45,190$, and the defect-zero blocks give $55,99,154,231,385$
\cite{m22mod11}. Hence there is no 24-dimensional absolutely irreducible linear $kM_{22}$-module.
Blocks~34 and~37 for $12.M_{22}$ in the same tables contain the degree-24 Brauer characters
$\varphi_{43},\varphi_{44}$, consistently with the existence of the ATLAS projective representations $24a,24b$
\cite{atlas-24a,atlas-24b}. We do not identify which character corresponds to each matrix representation.

\subsubsection{The reducible case}

The standard generators of the ATLAS 22-point action are \cite{atlas-p22}
\begin{align*}
 a_0={}&(1\,13)(2\,8)(3\,16)(4\,12)(6\,22)(7\,17)(9\,10)(11\,14),\\
 b_0={}&(1\,22\,3\,21)(2\,18\,4\,13)(5\,12)
 (6\,11\,7\,15)(8\,14\,20\,10)(17\,19).
\end{align*}
Extend these permutations by fixing points~23 and~24, and for $\sigma\in S_{24}$ put
\[
 (P_\sigma)_{ij}=\begin{cases}
 1,&i=\sigma(j),\\
 0,&\text{otherwise}
 \end{cases}
 \quad(1\le i,j\le24).
\]
Then
\[
  a\longmapsto P_{a_0},\qquad b\longmapsto P_{b_0}
\]
is a 24-dimensional linear representation over $\F_{11}$, namely the direct sum of the 22-point permutation representation and two trivial representations.
The 22-point action is nontrivial and is faithful by simplicity of $M_{22}$.
These two permutation matrices therefore satisfy \eqref{eq:presentation} as ordinary matrix identities.

\subsection{When the coefficient field is exactly \texorpdfstring{$\F_{11}$}{F11}}

The term ``modular representation in characteristic~11'' usually includes representations over $\overline{\F}_{11}$ or a finite extension.
The absolutely irreducible projective representation in the theorem is defined over $\F_{121}$,
so in this standard sense the existence question has an affirmative answer.

If instead the coefficient field is required to be exactly $\F_{11}$, then $\F_{11}^{\times}\cong C_{10}$ contains no scalar of order~12.
Since $M_{22}$ is perfect, the universal coefficient sequence in group cohomology
\cite[Ex.~6.1.5(3), Ex.~6.9.1(2)]{weibel1994} gives
\[
 H^2(M_{22},\F_{11}^{\times})
 \cong\operatorname{Hom}(C_{12},C_{10})\cong C_2.
\]
More directly, there is a homomorphism from the universal central extension $12.M_{22}$
to the central extension obtained by pulling back $\GL_{24}(\F_{11})$ along the projective representation
\cite[Thm.~6.9.5]{weibel1994}. The image of the center lies in $C_{10}$ and therefore has order~1 or~2,
so the representation factors through $M_{22}$ or $2.M_{22}$.
Thus an absolutely irreducible projective representation reduces to an absolutely irreducible linear representation of one of these two groups.
As already noted, the irreducible degrees of $M_{22}$ in characteristic~11 do not include~24.
The degrees of the irreducible representations of $2.M_{22}$ on which the center acts nontrivially are
\[
 10,10,56,64,126,154,154,330,440,
\]
which also do not include~24 \cite[pp.~1--2, Blocks~7--11]{m22mod11}.
Hence \textbf{no such representation exists if the coefficient field is exactly $\F_{11}$ and absolute irreducibility is required}.

\section{Comparison with previous work}

Kond\=o constructed an $M_{22}$ action on a supersingular K3 surface in characteristic~11
from the negative-definite Niemeier lattice with root system $A_1^{24}$
\cite[\S2.3, Lemma~3.2, Case~1]{kondo2006}.
His construction uses lattices and the Torelli theorem; it does not provide coordinate formulas on the degree-8 model.
Ohashi--Sch\"utt give a classification of finite symplectic groups that includes characteristic~11
\cite[Thm.~1.2, Cor.~1.4]{ohashi-schuett2026}.
Brandhorst--Hashimoto pose the problem of finding a projective model with a linear $M_{22}$ action in characteristic~11
\cite[Open Problem~(3), p.~787]{brandhorst-hashimoto2021}.
What we make explicit here is the passage from the abstract lattice action to the model \eqref{eq:k3-main}
through a marking by 20 conics and two Frobenius graphs, yielding the degree-11 formula
\eqref{eq:order5-four-seeds} for an element of order~5 and the recursion \eqref{eq:all-cremona-recursion} for the full group.
For the degree-44 model on which the full group acts linearly, we establish
only existence; we have not determined a basis of 24 coordinates,
the equations or the action matrices.
We therefore do not claim to solve the above problem of an explicit linear model.

\clearpage
\appendix
\section{Four polynomials defining the order-five generator}\label{app:order5-seeds}
Put $z_i=x_i^2$. Using the rows $(m,P)$ of each table, define
\[
 S_j(x)=\sum_{\text{rows of the table for }S_j}m(x,\mathbf z)P(\mathbf z)
.
\]
Integer coefficients are reduced modulo 11.
Every term has total degree 11 in $x$. The four tables together with
\eqref{eq:order5-four-seeds} determine all six components completely.
\begingroup
\small
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.35}
\subsection*{Definition of \texorpdfstring{$S_1$}{S1}}
\begin{longtable}{@{}p{0.21\linewidth}p{0.75\linewidth}@{}}
\toprule
$m$ & $P(\mathbf z)$ \\ \midrule
\endfirsthead
\toprule $m$ & $P(\mathbf z)$ (continued)\\ \midrule \endhead
\bottomrule\endfoot
\(x_3\) & \(\begin{aligned}[t] &z_1^{3}z_4z_6+3z_1z_2z_5^{3}+4z_1z_6^{4}-5z_2z_3z_4^{3}\\[-1pt]&+5z_3z_5^{3}z_6-2z_3z_5z_6^{3}-z_4^{3}z_5z_6+2z_4z_5^{2}z_6^{2}\\[-1pt]&-3z_5^{4}z_6+2z_5z_6^{4}\end{aligned}\) \\
\(\iota x_3x_5x_6\) & \(\begin{aligned}[t] &-2z_1^{2}z_4^{2}+3z_1z_2z_5^{2}+4z_2z_4^{2}z_6-3z_3z_6^{3}\\[-1pt]&-3z_4z_5^{2}z_6+5z_5^{2}z_6^{2}-z_5z_6^{3}\end{aligned}\) \\
\(x_3x_4x_6\) & \(\begin{aligned}[t] &2z_1^{2}z_3z_5-3z_2^{3}z_4+2z_2z_4^{2}z_5-3z_3^{2}z_6^{2}\\[-1pt]&+4z_4^{2}z_5z_6-5z_5^{4}+3z_5z_6^{3}\end{aligned}\) \\
\(\iota x_3x_4x_5\) & \(\begin{aligned}[t] &-2z_1^{2}z_2z_3+3z_1z_4^{3}+3z_1z_5^{2}z_6+z_2^{2}z_4z_6\\[-1pt]&+5z_4^{4}+3z_4^{2}z_5z_6+z_4z_5z_6^{2}\end{aligned}\) \\
\(x_2x_3x_5\) & \(\begin{aligned}[t] &-2z_1^{2}z_3z_4+5z_1z_6^{3}+4z_2z_4z_5^{2}-2z_3^{2}z_4z_5\\[-1pt]&+3z_3^{2}z_5z_6+z_4^{3}z_5-z_5z_6^{3}\end{aligned}\) \\
\(\iota x_2x_3x_4\) & \(\begin{aligned}[t] &5z_1^{3}z_5+z_1z_3z_4z_5+4z_1z_5^{2}z_6+z_3z_4^{3}\\[-1pt]&+5z_4^{3}z_5+2z_4^{2}z_5z_6+5z_4z_6^{3}\end{aligned}\) \\
\(x_2x_3x_4x_5x_6\) & \(\begin{aligned}[t] &5z_2^{3}-5z_2^{2}z_6+z_2z_5z_6-5z_3z_6^{2}\\[-1pt]&+5z_5^{3}\end{aligned}\) \\
\(\iota x_1x_2x_4\) & \(\begin{aligned}[t] &5z_1z_3z_4z_5-2z_1z_3z_6^{2}-3z_2z_3^{2}z_4-4z_3z_5^{3}\\[-1pt]&+4z_3z_5^{2}z_6+3z_3z_6^{3}+2z_4z_5z_6^{2}\end{aligned}\) \\
\end{longtable}
\Needspace{13\baselineskip}
\subsection*{Definition of \texorpdfstring{$S_2$}{S2}}
\begin{longtable}{@{}p{0.21\linewidth}p{0.75\linewidth}@{}}
\toprule
$m$ & $P(\mathbf z)$ \\ \midrule
\endfirsthead
\toprule $m$ & $P(\mathbf z)$ (continued)\\ \midrule \endhead
\bottomrule\endfoot
\(\iota x_3x_5x_6\) & \(\begin{aligned}[t] &-2z_2^{2}z_4z_6-3z_2z_3^{2}z_5+3z_2z_4^{2}z_5-2z_3^{4}\\[-1pt]&+3z_3z_6^{3}-4z_4^{3}z_6+5z_4^{2}z_5^{2}+2z_4z_6^{3}\end{aligned}\) \\
\(\iota x_3x_4x_5\) & \(\begin{aligned}[t] &-z_2z_3^{3}+5z_3z_4z_5^{2}+4z_3z_6^{3}-3z_4^{3}z_5\\[-1pt]&-z_4z_5z_6^{2}+5z_5^{3}z_6-5z_5z_6^{3}\end{aligned}\) \\
\(\iota x_2x_3x_6\) & \(\begin{aligned}[t] &2z_1z_4z_6^{2}-4z_2z_3^{2}z_5-3z_2z_3^{2}z_6+3z_3z_4^{2}z_5\\[-1pt]&-4z_4^{3}z_5+3z_5^{2}z_6^{2}-2z_6^{4}\end{aligned}\) \\
\(\iota x_2x_3x_4\) & \(\begin{aligned}[t] &z_1z_4^{3}+3z_2^{2}z_3z_5+2z_3^{2}z_6^{2}-2z_3z_4^{2}z_6\\[-1pt]&-2z_4^{3}z_5+5z_4^{2}z_5^{2}+z_5^{3}z_6\end{aligned}\) \\
\end{longtable}
\Needspace{14\baselineskip}
\subsection*{Definition of \texorpdfstring{$S_3$}{S3}}
\begin{longtable}{@{}p{0.21\linewidth}p{0.75\linewidth}@{}}
\toprule
$m$ & $P(\mathbf z)$ \\ \midrule
\endfirsthead
\toprule $m$ & $P(\mathbf z)$ (continued)\\ \midrule \endhead
\bottomrule\endfoot
\(\iota x_3\) & \(\begin{aligned}[t] &-4z_1z_2^{2}z_4^{2}+3z_1z_2^{2}z_6^{2}+4z_1z_3z_4z_5z_6+5z_2z_5^{2}z_6^{2}\\[-1pt]&-z_3z_4z_5^{2}z_6-5z_4^{4}z_5+3z_4z_5^{2}z_6^{2}-2z_4z_6^{4}\\[-1pt]&+4z_6^{5}\end{aligned}\) \\
\(\iota x_3x_4x_6\) & \(\begin{aligned}[t] &-5z_1^{2}z_5^{2}-5z_2^{2}z_3^{2}-4z_2z_3z_6^{2}+5z_4^{4}\\[-1pt]&+4z_5^{3}z_6+z_5^{2}z_6^{2}-5z_5z_6^{3}\end{aligned}\) \\
\(\iota x_2x_3x_5\) & \(\begin{aligned}[t] &4z_2^{2}z_3z_5-2z_3^{2}z_5^{2}+4z_3z_6^{3}-3z_4^{4}\\[-1pt]&+z_4^{2}z_5z_6-3z_5^{2}z_6^{2}+z_6^{4}\end{aligned}\) \\
\(\iota x_2x_3x_4x_5x_6\) & \(\begin{aligned}[t] &-z_3^{3}+2z_4^{3}+3z_4z_5^{2}+3z_4z_5z_6\\[-1pt]&-z_5^{2}z_6\end{aligned}\) \\
\end{longtable}
\Needspace{24\baselineskip}
\subsection*{Definition of \texorpdfstring{$S_5$}{S5}}
\begin{longtable}{@{}p{0.21\linewidth}p{0.75\linewidth}@{}}
\toprule
$m$ & $P(\mathbf z)$ \\ \midrule
\endfirsthead
\toprule $m$ & $P(\mathbf z)$ (continued)\\ \midrule \endhead
\bottomrule\endfoot
\(\iota x_6z_6\) & \(\begin{aligned}[t] &3z_1z_2z_3z_5-4z_2^{4}-z_2z_5z_6^{2}+5z_4^{2}z_6^{2}\\[-1pt]&-4z_4z_6^{3}-4z_5^{4}\end{aligned}\) \\
\(x_5\) & \(\begin{aligned}[t] &2z_3^{3}z_4z_5-z_3^{3}z_6^{2}+2z_3z_4z_5z_6^{2}+4z_5z_6^{4}\end{aligned}\) \\
\(\iota x_4z_2z_5z_6\) & \(\begin{aligned}[t] &3z_1z_3-2z_4z_6\end{aligned}\) \\
\(x_2\) & \(\begin{aligned}[t] &-z_2z_5^{4}+5z_3^{5}+5z_3^{2}z_4^{2}z_6+3z_4z_5^{2}z_6^{2}\\[-1pt]&+5z_5z_6^{4}-2z_6^{5}\end{aligned}\) \\
\(\iota x_2x_5x_6\) & \(\begin{aligned}[t] &-2z_1z_3z_6^{2}+3z_2^{2}z_5^{2}-5z_3^{2}z_4z_6-2z_4z_5^{2}z_6\\[-1pt]&-z_4z_5z_6^{2}-2z_6^{4}\end{aligned}\) \\
\(\iota x_2x_4x_5z_6^{4}\) & \(\begin{aligned}[t] &5\end{aligned}\) \\
\(\iota x_1x_3x_6\) & \(\begin{aligned}[t] &-5z_1z_3z_6^{2}+4z_2^{2}z_5^{2}+4z_2z_5z_6^{2}+4z_4^{2}z_6^{2}\end{aligned}\) \\
\(x_1x_3x_5\) & \(\begin{aligned}[t] &3z_2^{2}z_3z_4-z_3^{2}z_4z_6+2z_5^{2}z_6^{2}\end{aligned}\) \\
\(\iota x_1x_3x_4z_6^{2}\) & \(\begin{aligned}[t] &4z_2z_5-z_4z_6\end{aligned}\) \\
\(x_1x_2x_3\) & \(\begin{aligned}[t] &-2z_3^{3}z_6+3z_3z_5z_6^{2}-3z_4^{2}z_6^{2}-4z_4z_6^{3}\\[-1pt]&-5z_5^{4}\end{aligned}\) \\
\(\iota x_1x_2x_3x_5x_6z_3\) & \(\begin{aligned}[t] &z_1z_6-z_2^{2}\end{aligned}\) \\
\(\iota x_1x_2x_3x_4x_5\) & \(\begin{aligned}[t] &z_3z_5^{2}-2z_6^{3}\end{aligned}\) \\
\end{longtable}
\endgroup

\begin{landscape}
\subsection*{Code for SINGULAR}
The following code for SINGULAR checks that the automorphism $g$ preserves our K3 surface $X_8$.

\begin{verbatim}
// Appendix A: polynomials S1,S2,S3,S5 over F_11(I), I^2 = -1  (k2 = F_121)
// z_i = x_i^2 ;  S_j = sum over rows of  m * P(z)
ring R = (11,I),(x1,x2,x3,x4,x5,x6),dp;
minpoly = I^2+1;

poly z1 = x1^2;  poly z2 = x2^2;  poly z3 = x3^2;
poly z4 = x4^2;  poly z5 = x5^2;  poly z6 = x6^2;

// Definition of S1
poly S1 =
    x3*(z1^3*z4*z6 +3*z1*z2*z5^3 +4*z1*z6^4 -5*z2*z3*z4^3 +5*z3*z5^3*z6 -2*z3*z5*z6^3 -z4^3*z5*z6
        +2*z4*z5^2*z6^2 -3*z5^4*z6 +2*z5*z6^4)
  + I*x3*x5*x6*(-2*z1^2*z4^2 +3*z1*z2*z5^2 +4*z2*z4^2*z6 -3*z3*z6^3 -3*z4*z5^2*z6 +5*z5^2*z6^2 -z5*z6^3)
  + x3*x4*x6*(2*z1^2*z3*z5 -3*z2^3*z4 +2*z2*z4^2*z5 -3*z3^2*z6^2 +4*z4^2*z5*z6 -5*z5^4 +3*z5*z6^3)
  + I*x3*x4*x5*(-2*z1^2*z2*z3 +3*z1*z4^3 +3*z1*z5^2*z6 +z2^2*z4*z6 +5*z4^4 +3*z4^2*z5*z6 +z4*z5*z6^2)
  + x2*x3*x5*(-2*z1^2*z3*z4 +5*z1*z6^3 +4*z2*z4*z5^2 -2*z3^2*z4*z5 +3*z3^2*z5*z6 +z4^3*z5 -z5*z6^3)
  + I*x2*x3*x4*(5*z1^3*z5 +z1*z3*z4*z5 +4*z1*z5^2*z6 +z3*z4^3 +5*z4^3*z5 +2*z4^2*z5*z6 +5*z4*z6^3)
  + x2*x3*x4*x5*x6*(5*z2^3 -5*z2^2*z6 +z2*z5*z6 -5*z3*z6^2 +5*z5^3)
  + I*x1*x2*x4*(5*z1*z3*z4*z5 -2*z1*z3*z6^2 -3*z2*z3^2*z4 -4*z3*z5^3 +4*z3*z5^2*z6 +3*z3*z6^3 +2*z4*z5*z6^2)
;

// Definition of S2
poly S2 =
    I*x3*x5*x6*(-2*z2^2*z4*z6 -3*z2*z3^2*z5 +3*z2*z4^2*z5 -2*z3^4 +3*z3*z6^3 -4*z4^3*z6 +5*z4^2*z5^2
        +2*z4*z6^3)
  + I*x3*x4*x5*(-z2*z3^3 +5*z3*z4*z5^2 +4*z3*z6^3 -3*z4^3*z5 -z4*z5*z6^2 +5*z5^3*z6 -5*z5*z6^3)
  + I*x2*x3*x6*(2*z1*z4*z6^2 -4*z2*z3^2*z5 -3*z2*z3^2*z6 +3*z3*z4^2*z5 -4*z4^3*z5 +3*z5^2*z6^2 -2*z6^4)
  + I*x2*x3*x4*(z1*z4^3 +3*z2^2*z3*z5 +2*z3^2*z6^2 -2*z3*z4^2*z6 -2*z4^3*z5 +5*z4^2*z5^2 +z5^3*z6)
;

// Definition of S3
poly S3 =
    I*x3*(-4*z1*z2^2*z4^2 +3*z1*z2^2*z6^2 +4*z1*z3*z4*z5*z6 +5*z2*z5^2*z6^2 -z3*z4*z5^2*z6 -5*z4^4*z5
        +3*z4*z5^2*z6^2 -2*z4*z6^4 +4*z6^5)
  + I*x3*x4*x6*(-5*z1^2*z5^2 -5*z2^2*z3^2 -4*z2*z3*z6^2 +5*z4^4 +4*z5^3*z6 +z5^2*z6^2 -5*z5*z6^3)
  + I*x2*x3*x5*(4*z2^2*z3*z5 -2*z3^2*z5^2 +4*z3*z6^3 -3*z4^4 +z4^2*z5*z6 -3*z5^2*z6^2 +z6^4)
  + I*x2*x3*x4*x5*x6*(-z3^3 +2*z4^3 +3*z4*z5^2 +3*z4*z5*z6 -z5^2*z6)
;

// Definition of S5
poly S5 =
    I*x6*z6*(3*z1*z2*z3*z5 -4*z2^4 -z2*z5*z6^2 +5*z4^2*z6^2 -4*z4*z6^3 -4*z5^4)
  + x5*(2*z3^3*z4*z5 -z3^3*z6^2 +2*z3*z4*z5*z6^2 +4*z5*z6^4)
  + I*x4*z2*z5*z6*(3*z1*z3 -2*z4*z6)
  + x2*(-z2*z5^4 +5*z3^5 +5*z3^2*z4^2*z6 +3*z4*z5^2*z6^2 +5*z5*z6^4 -2*z6^5)
  + I*x2*x5*x6*(-2*z1*z3*z6^2 +3*z2^2*z5^2 -5*z3^2*z4*z6 -2*z4*z5^2*z6 -z4*z5*z6^2 -2*z6^4)
  + I*x2*x4*x5*z6^4*(5)
  + I*x1*x3*x6*(-5*z1*z3*z6^2 +4*z2^2*z5^2 +4*z2*z5*z6^2 +4*z4^2*z6^2)
  + x1*x3*x5*(3*z2^2*z3*z4 -z3^2*z4*z6 +2*z5^2*z6^2)
  + I*x1*x3*x4*z6^2*(4*z2*z5 -z4*z6)
  + x1*x2*x3*(-2*z3^3*z6 +3*z3*z5*z6^2 -3*z4^2*z6^2 -4*z4*z6^3 -5*z5^4)
  + I*x1*x2*x3*x5*x6*z3*(z1*z6 -z2^2)
  + I*x1*x2*x3*x4*x5*(z3*z5^2 -2*z6^3)
;

// conjugation of F_121/F_11
proc cj(poly f)
{
  poly r = 0;
  poly g = f;
  while (g != 0)
  {
    r = r + (leadcoef(g)^11) * leadmonom(g);   // 11th power of each coefficient
    g = g - lead(g);
  }
  return(r);
}

// Equation (19)
map t0 = R, x3,x2,x1,x6,-x5,x4;   // tau0
map t1 = R, x3,x2,x1,-x6,-x5,-x4; // tau1
poly G1 = S1 - t1(S1);
poly G2 = S2 - t0(S2);
poly G3 = S3 + t0(S3);
poly G5 = S5 + t1(S5);
poly G4 = I*cj(G1);
poly G6 = -cj(G5);

// Equation (1)
poly q1 = x1^2 + x4^2 + 3*x5^2 + 8*x6^2;
poly q2 = x2^2 + 3*x4^2 + x5^2 + 3*x6^2;
poly q3 = x3^2 + 8*x4^2 + 3*x5^2 + x6^2;
ideal J = std(ideal(q1,q2,q3));

// automorphism g in Equation (19)
map g = R, G1,G2,G3,G4,G5,G6;

// check that g^*(J) is contained in J
ideal pb = g(q1), g(q2), g(q3);   // g^* q_i
ideal r  = reduce(pb, J);

r; // ==> zero ideal
size(r) == 0; // ==> 1 (true)
\end{verbatim}
\end{landscape}

\begin{landscape}
\section{\texorpdfstring{Generating matrix $A$ for the representation $24a$}{Generating matrix A for the representation 24a}}\label{app:matrix-a}
\noindent Let $z^2+7z+2=0$ and $\ord(z)=120$, and write $A=(a_{ij})_{1\le i,j\le24}$.
Zero entries are denoted by $\cdot$ for readability.\par\smallskip
\noindent\textbf{Columns $1$--$12$}\par\smallskip
\par\smallskip
\begingroup\centering
\fontsize{9}{10.6}\selectfont
\setlength{\tabcolsep}{4.2pt}
\renewcommand{\arraystretch}{1.00}
\begin{tabular}{c@{\qquad}*{12}{c}}
\toprule
$i\backslash j$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$ & $11$ & $12$ \\
\midrule
$1$ & $\cdot$ & $z^{120}$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$2$ & $z^{120}$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$3$ & $\cdot$ & $\cdot$ & $\cdot$ & $z^{120}$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$4$ & $\cdot$ & $\cdot$ & $z^{120}$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$5$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $z^{120}$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$6$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $z^{120}$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$7$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $z^{120}$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$8$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $z^{120}$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$9$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $z^{120}$ \\
$10$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$11$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$12$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $z^{120}$ & $\cdot$ & $\cdot$ & $\cdot$ \\
\addlinespace[2pt]
$13$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$14$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $z^{120}$ & $\cdot$ & $\cdot$ \\
$15$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$16$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $z^{120}$ & $\cdot$ \\
$17$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$18$ & $z^{65}$ & $z^{64}$ & $z^{37}$ & $z^{76}$ & $z^{70}$ & $z^{81}$ & $z^{76}$ & $z^{93}$ & $\cdot$ & $z^{75}$ & $z^{45}$ & $z^{4}$ \\
$19$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$20$ & $z^{96}$ & $z^{14}$ & $z^{71}$ & $z^{120}$ & $z^{29}$ & $z^{59}$ & $z^{5}$ & $z^{18}$ & $z^{54}$ & $z^{23}$ & $z^{88}$ & $z^{75}$ \\
$21$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$22$ & $z^{41}$ & $z^{111}$ & $z^{89}$ & $z^{28}$ & $z^{47}$ & $z^{119}$ & $z^{116}$ & $z^{114}$ & $z^{19}$ & $z^{67}$ & $z^{89}$ & $z^{89}$ \\
$23$ & $z^{84}$ & $z^{102}$ & $z^{76}$ & $z^{101}$ & $z^{115}$ & $z^{58}$ & $z^{99}$ & $z^{106}$ & $z^{29}$ & $z^{62}$ & $z^{111}$ & $z^{12}$ \\
$24$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
\bottomrule
\end{tabular}\par
\endgroup
\end{landscape}
\begin{landscape}
\noindent{\large\bfseries Appendix~\ref{app:matrix-a} (continued)\quad Generating matrix $A$ for $24a$}\par\medskip
\noindent\textbf{Columns $13$--$24$}\par\smallskip
\par\smallskip
\begingroup\centering
\fontsize{9}{10.6}\selectfont
\setlength{\tabcolsep}{4.2pt}
\renewcommand{\arraystretch}{1.00}
\begin{tabular}{c@{\qquad}*{12}{c}}
\toprule
$i\backslash j$ & $13$ & $14$ & $15$ & $16$ & $17$ & $18$ & $19$ & $20$ & $21$ & $22$ & $23$ & $24$ \\
\midrule
$1$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$2$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$3$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$4$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$5$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$6$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$7$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$8$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$9$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$10$ & $\cdot$ & $z^{120}$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$11$ & $\cdot$ & $\cdot$ & $\cdot$ & $z^{120}$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$12$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
\addlinespace[2pt]
$13$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $z^{120}$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$14$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$15$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $z^{120}$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$16$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$17$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $z^{120}$ \\
$18$ & $z^{54}$ & $z^{90}$ & $z^{21}$ & $z^{115}$ & $z^{74}$ & $z^{47}$ & $z^{2}$ & $z^{43}$ & $z^{118}$ & $z^{88}$ & $z^{6}$ & $z^{82}$ \\
$19$ & $z^{120}$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$20$ & $z^{38}$ & $z^{96}$ & $z^{21}$ & $z^{15}$ & $z^{12}$ & $z^{113}$ & $z^{75}$ & $z^{119}$ & $z^{86}$ & $z^{9}$ & $z^{24}$ & $z^{67}$ \\
$21$ & $\cdot$ & $\cdot$ & $z^{120}$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$22$ & $z^{37}$ & $z^{38}$ & $z^{30}$ & $z^{37}$ & $z^{35}$ & $z^{73}$ & $z^{21}$ & $z^{5}$ & $z^{25}$ & $z^{21}$ & $z^{49}$ & $z^{96}$ \\
$23$ & $z^{84}$ & $z^{71}$ & $z^{6}$ & $z^{68}$ & $z^{3}$ & $z^{30}$ & $z^{99}$ & $z^{65}$ & $z^{47}$ & $z^{52}$ & $z^{20}$ & $z^{101}$ \\
$24$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $z^{120}$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
\bottomrule
\end{tabular}\par
\endgroup
\end{landscape}
\begin{landscape}
\section{\texorpdfstring{Generating matrix $B$ for the representation $24a$}{Generating matrix B for the representation 24a}}\label{app:matrix-b}
\noindent Let $z^2+7z+2=0$ and $\ord(z)=120$, and write $B=(b_{ij})_{1\le i,j\le24}$.
Zero entries are denoted by $\cdot$ for readability.\par\smallskip
\noindent\textbf{Columns $1$--$12$}\par\smallskip
\par\smallskip
\begingroup\centering
\fontsize{9}{10.6}\selectfont
\setlength{\tabcolsep}{4.2pt}
\renewcommand{\arraystretch}{1.00}
\begin{tabular}{c@{\qquad}*{12}{c}}
\toprule
$i\backslash j$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$ & $11$ & $12$ \\
\midrule
$1$ & $z^{90}$ & $z^{72}$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$2$ & $\cdot$ & $\cdot$ & $z^{120}$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$3$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $z^{120}$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$4$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $z^{120}$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$5$ & $\cdot$ & $z^{90}$ & $z^{120}$ & $\cdot$ & $z^{30}$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$6$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $z^{120}$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$7$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $z^{120}$ & $\cdot$ & $\cdot$ \\
$8$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $z^{120}$ & $\cdot$ \\
$9$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$10$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$11$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$12$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
\addlinespace[2pt]
$13$ & $\cdot$ & $\cdot$ & $\cdot$ & $z^{120}$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$14$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$15$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$16$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$17$ & $z^{43}$ & $z^{80}$ & $z^{10}$ & $z^{100}$ & $z^{36}$ & $z^{55}$ & $z^{5}$ & $z^{59}$ & $z^{62}$ & $z^{45}$ & $z^{10}$ & $z^{48}$ \\
$18$ & $z^{12}$ & $z^{114}$ & $z^{24}$ & $\cdot$ & $z^{90}$ & $\cdot$ & $\cdot$ & $\cdot$ & $z^{102}$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$19$ & $z^{116}$ & $z^{72}$ & $z^{81}$ & $z^{111}$ & $z^{74}$ & $z^{44}$ & $z^{87}$ & $z^{88}$ & $z^{101}$ & $z^{9}$ & $z^{66}$ & $z^{103}$ \\
$20$ & $z^{114}$ & $z^{40}$ & $z^{48}$ & $z^{27}$ & $z^{53}$ & $z^{33}$ & $z^{118}$ & $z^{91}$ & $z^{110}$ & $z^{22}$ & $z^{114}$ & $z^{53}$ \\
$21$ & $z^{116}$ & $z^{17}$ & $z^{95}$ & $z^{40}$ & $z^{72}$ & $z^{111}$ & $z^{98}$ & $z^{92}$ & $z^{98}$ & $z^{34}$ & $z^{56}$ & $z^{48}$ \\
$22$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $z^{120}$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$23$ & $z^{20}$ & $z^{118}$ & $z^{43}$ & $z^{54}$ & $z^{45}$ & $z^{44}$ & $z^{82}$ & $z^{92}$ & $z^{73}$ & $z^{70}$ & $z^{72}$ & $z^{77}$ \\
$24$ & $z^{79}$ & $z^{28}$ & $z^{30}$ & $z^{84}$ & $z^{12}$ & $z^{16}$ & $z^{53}$ & $z^{78}$ & $z^{27}$ & $z^{81}$ & $z^{69}$ & $z^{24}$ \\
\bottomrule
\end{tabular}\par
\endgroup
\end{landscape}
\begin{landscape}
\noindent{\large\bfseries Appendix~\ref{app:matrix-b} (continued)\quad Generating matrix $B$ for $24a$}\par\medskip
\noindent\textbf{Columns $13$--$24$}\par\smallskip
\par\smallskip
\begingroup\centering
\fontsize{9}{10.6}\selectfont
\setlength{\tabcolsep}{4.2pt}
\renewcommand{\arraystretch}{1.00}
\begin{tabular}{c@{\qquad}*{12}{c}}
\toprule
$i\backslash j$ & $13$ & $14$ & $15$ & $16$ & $17$ & $18$ & $19$ & $20$ & $21$ & $22$ & $23$ & $24$ \\
\midrule
$1$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$2$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$3$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$4$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$5$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$6$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$7$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$8$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$9$ & $z^{120}$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$10$ & $\cdot$ & $\cdot$ & $z^{120}$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$11$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $z^{120}$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$12$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $z^{120}$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
\addlinespace[2pt]
$13$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$14$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $z^{120}$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$15$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $z^{120}$ & $\cdot$ & $\cdot$ \\
$16$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $z^{120}$ & $\cdot$ \\
$17$ & $z^{7}$ & $z^{108}$ & $z^{99}$ & $z^{46}$ & $z^{97}$ & $z^{38}$ & $z^{40}$ & $z^{117}$ & $z^{85}$ & $z^{14}$ & $z^{29}$ & $z^{66}$ \\
$18$ & $\cdot$ & $\cdot$ & $z^{48}$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $z^{48}$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$19$ & $z^{41}$ & $z^{108}$ & $z^{110}$ & $z^{17}$ & $z^{15}$ & $z^{60}$ & $z^{28}$ & $z^{88}$ & $z^{79}$ & $z^{21}$ & $z^{111}$ & $z^{9}$ \\
$20$ & $z^{101}$ & $z^{45}$ & $z^{87}$ & $z^{59}$ & $z^{118}$ & $z^{20}$ & $z^{57}$ & $z^{106}$ & $z^{29}$ & $z^{10}$ & $z^{42}$ & $z^{82}$ \\
$21$ & $z^{42}$ & $z^{41}$ & $z^{98}$ & $z^{117}$ & $z^{48}$ & $z^{23}$ & $z^{112}$ & $z^{19}$ & $z^{71}$ & $z^{65}$ & $z^{1}$ & $z^{120}$ \\
$22$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ & $\cdot$ \\
$23$ & $z^{85}$ & $z^{35}$ & $z^{5}$ & $z^{7}$ & $z^{89}$ & $z^{41}$ & $z^{20}$ & $z^{105}$ & $z^{61}$ & $z^{96}$ & $z^{103}$ & $z^{50}$ \\
$24$ & $z^{66}$ & $z^{55}$ & $z^{120}$ & $z^{118}$ & $z^{61}$ & $z^{75}$ & $z^{9}$ & $z^{8}$ & $z^{2}$ & $z^{8}$ & $z^{108}$ & $z^{76}$ \\
\bottomrule
\end{tabular}\par
\endgroup
\end{landscape}
\begin{landscape}
\section{\texorpdfstring{The $22\times22$ integral matrix of the $M_{22}$ generator $A_\alpha$}
{The 22 by 22 integral matrix of the M22 generator A-alpha}}\label{app:ns-action-alpha}
\noindent We use the basis $\mathcal B=(s_0,k_1,\ldots,k_{21})$ and the column-vector convention.\par\smallskip
\noindent $A_\alpha=(a^{(\alpha)}_{ij})_{1\le i,j\le22}$. The central gap separates columns $1$--$11$ from columns $12$--$22$.\par\smallskip
\par\smallskip
\begingroup\centering
\footnotesize
\setlength{\tabcolsep}{2.6pt}
\renewcommand{\arraystretch}{1.03}
\begin{tabular}{c*{11}{r}@{\hspace{9pt}}*{11}{r}}
\toprule
$i\backslash j$ & \multicolumn{11}{c}{Columns $1$--$11$} & \multicolumn{11}{c}{Columns $12$--$22$} \\
\cmidrule(lr){2-12}\cmidrule(lr){13-23}
 & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$ & $11$ & $12$ & $13$ & $14$ & $15$ & $16$ & $17$ & $18$ & $19$ & $20$ & $21$ & $22$ \\
\midrule
$1$ & $1$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ \\
$2$ & $-11$ & $0$ & $1$ & $0$ & $0$ & $0$ & $1$ & $1$ & $1$ & $0$ & $1$ & $0$ & $0$ & $2$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ \\
$3$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ \\
$4$ & $-11$ & $1$ & $0$ & $1$ & $0$ & $0$ & $1$ & $1$ & $0$ & $1$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $2$ & $0$ & $0$ & $0$ & $0$ & $0$ \\
$5$ & $0$ & $1$ & $1$ & $0$ & $0$ & $1$ & $0$ & $1$ & $0$ & $1$ & $1$ & $0$ & $2$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ \\
$6$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ \\
$7$ & $0$ & $-7$ & $-8$ & $-8$ & $-7$ & $-7$ & $-7$ & $-11$ & $-7$ & $-8$ & $-8$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ \\
$8$ & $-11$ & $0$ & $1$ & $0$ & $1$ & $1$ & $1$ & $1$ & $0$ & $1$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $2$ & $0$ & $0$ & $0$ & $0$ \\
$9$ & $0$ & $0$ & $1$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ \\
$10$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ \\
$11$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ \\
\addlinespace[2pt]
$12$ & $22$ & $0$ & $-1$ & $0$ & $0$ & $-1$ & $-1$ & $-1$ & $-1$ & $-1$ & $0$ & $0$ & $0$ & $-1$ & $1$ & $0$ & $-1$ & $-1$ & $0$ & $0$ & $0$ & $0$ \\
$13$ & $11$ & $0$ & $-1$ & $0$ & $0$ & $-1$ & $-1$ & $-1$ & $-1$ & $-1$ & $-1$ & $0$ & $0$ & $-1$ & $0$ & $0$ & $0$ & $-1$ & $0$ & $0$ & $0$ & $0$ \\
$14$ & $11$ & $4$ & $3$ & $4$ & $3$ & $3$ & $3$ & $5$ & $3$ & $3$ & $4$ & $1$ & $1$ & $1$ & $1$ & $1$ & $1$ & $0$ & $1$ & $1$ & $1$ & $1$ \\
$15$ & $11$ & $3$ & $3$ & $4$ & $3$ & $3$ & $2$ & $4$ & $3$ & $2$ & $3$ & $2$ & $0$ & $0$ & $1$ & $1$ & $0$ & $0$ & $1$ & $1$ & $1$ & $1$ \\
$16$ & $11$ & $3$ & $3$ & $4$ & $3$ & $3$ & $3$ & $5$ & $4$ & $3$ & $4$ & $1$ & $1$ & $1$ & $1$ & $2$ & $0$ & $0$ & $1$ & $1$ & $1$ & $1$ \\
$17$ & $22$ & $3$ & $3$ & $4$ & $3$ & $3$ & $2$ & $4$ & $3$ & $3$ & $3$ & $1$ & $1$ & $0$ & $1$ & $1$ & $0$ & $0$ & $1$ & $1$ & $1$ & $1$ \\
$18$ & $11$ & $3$ & $3$ & $4$ & $3$ & $2$ & $3$ & $5$ & $3$ & $3$ & $3$ & $1$ & $0$ & $1$ & $1$ & $1$ & $1$ & $0$ & $1$ & $1$ & $1$ & $1$ \\
$19$ & $11$ & $-1$ & $-1$ & $0$ & $0$ & $-1$ & $-1$ & $-1$ & $0$ & $-1$ & $-1$ & $0$ & $-1$ & $0$ & $0$ & $0$ & $-1$ & $-1$ & $1$ & $0$ & $0$ & $0$ \\
$20$ & $11$ & $-1$ & $-1$ & $0$ & $0$ & $-1$ & $-1$ & $-1$ & $0$ & $-2$ & $0$ & $0$ & $-1$ & $0$ & $0$ & $0$ & $-1$ & $-1$ & $0$ & $1$ & $0$ & $0$ \\
$21$ & $11$ & $0$ & $-2$ & $0$ & $0$ & $-1$ & $-1$ & $-1$ & $0$ & $-1$ & $-1$ & $0$ & $-1$ & $-1$ & $0$ & $0$ & $0$ & $-1$ & $0$ & $0$ & $1$ & $0$ \\
$22$ & $11$ & $3$ & $3$ & $4$ & $4$ & $3$ & $3$ & $4$ & $3$ & $3$ & $3$ & $1$ & $0$ & $0$ & $1$ & $1$ & $0$ & $1$ & $1$ & $1$ & $1$ & $2$ \\
\bottomrule
\end{tabular}\par
\endgroup
\end{landscape}
\begin{landscape}
\section{\texorpdfstring{The $22\times22$ integral matrix of the $M_{22}$ generator $A_\beta$}
{The 22 by 22 integral matrix of the M22 generator A-beta}}\label{app:ns-action-beta}
\noindent We use the basis $\mathcal B=(s_0,k_1,\ldots,k_{21})$ and the column-vector convention.\par\smallskip
\noindent $A_\beta=(a^{(\beta)}_{ij})_{1\le i,j\le22}$. The central gap separates columns $1$--$11$ from columns $12$--$22$.\par\smallskip
\par\smallskip
\begingroup\centering
\footnotesize
\setlength{\tabcolsep}{2.6pt}
\renewcommand{\arraystretch}{1.03}
\begin{tabular}{c*{11}{r}@{\hspace{9pt}}*{11}{r}}
\toprule
$i\backslash j$ & \multicolumn{11}{c}{Columns $1$--$11$} & \multicolumn{11}{c}{Columns $12$--$22$} \\
\cmidrule(lr){2-12}\cmidrule(lr){13-23}
 & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$ & $11$ & $12$ & $13$ & $14$ & $15$ & $16$ & $17$ & $18$ & $19$ & $20$ & $21$ & $22$ \\
\midrule
$1$ & $1$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ \\
$2$ & $-11$ & $1$ & $1$ & $1$ & $1$ & $1$ & $1$ & $0$ & $1$ & $1$ & $1$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $2$ \\
$3$ & $-11$ & $0$ & $1$ & $0$ & $0$ & $0$ & $1$ & $1$ & $1$ & $0$ & $1$ & $0$ & $0$ & $2$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ \\
$4$ & $-11$ & $-7$ & $-8$ & $-8$ & $-7$ & $-7$ & $-7$ & $-11$ & $-7$ & $-8$ & $-8$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ \\
$5$ & $0$ & $0$ & $1$ & $1$ & $1$ & $0$ & $0$ & $1$ & $1$ & $1$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $2$ & $0$ & $0$ & $0$ \\
$6$ & $-11$ & $1$ & $1$ & $0$ & $0$ & $1$ & $0$ & $1$ & $0$ & $1$ & $1$ & $0$ & $2$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ \\
$7$ & $0$ & $0$ & $0$ & $1$ & $0$ & $1$ & $1$ & $1$ & $1$ & $1$ & $1$ & $0$ & $0$ & $0$ & $0$ & $2$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ \\
$8$ & $-22$ & $1$ & $1$ & $1$ & $0$ & $1$ & $0$ & $1$ & $1$ & $0$ & $0$ & $2$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ \\
$9$ & $-11$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ \\
$10$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ \\
$11$ & $0$ & $1$ & $0$ & $0$ & $1$ & $0$ & $0$ & $1$ & $1$ & $1$ & $1$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $2$ & $0$ \\
\addlinespace[2pt]
$12$ & $44$ & $2$ & $2$ & $3$ & $3$ & $2$ & $3$ & $4$ & $2$ & $3$ & $2$ & $0$ & $0$ & $0$ & $1$ & $1$ & $1$ & $1$ & $1$ & $1$ & $1$ & $0$ \\
$13$ & $33$ & $-2$ & $-2$ & $-1$ & $-1$ & $-1$ & $-1$ & $-2$ & $-2$ & $-2$ & $-2$ & $-1$ & $-1$ & $-1$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-1$ & $-1$ \\
$14$ & $22$ & $-1$ & $-1$ & $-1$ & $0$ & $-1$ & $-1$ & $-2$ & $-2$ & $-1$ & $-2$ & $-1$ & $0$ & $-1$ & $0$ & $-1$ & $0$ & $0$ & $0$ & $0$ & $-1$ & $0$ \\
$15$ & $33$ & $2$ & $2$ & $2$ & $2$ & $2$ & $2$ & $3$ & $1$ & $2$ & $2$ & $0$ & $1$ & $0$ & $1$ & $0$ & $1$ & $1$ & $0$ & $1$ & $0$ & $0$ \\
$16$ & $33$ & $2$ & $3$ & $3$ & $3$ & $2$ & $3$ & $4$ & $2$ & $2$ & $2$ & $0$ & $0$ & $1$ & $1$ & $0$ & $1$ & $1$ & $1$ & $1$ & $0$ & $1$ \\
$17$ & $22$ & $3$ & $3$ & $3$ & $3$ & $2$ & $3$ & $5$ & $2$ & $3$ & $3$ & $0$ & $1$ & $1$ & $1$ & $0$ & $2$ & $1$ & $1$ & $1$ & $1$ & $0$ \\
$18$ & $22$ & $-1$ & $-2$ & $-1$ & $0$ & $-1$ & $-1$ & $-2$ & $-2$ & $-2$ & $-1$ & $-1$ & $-1$ & $-1$ & $0$ & $-1$ & $0$ & $0$ & $-1$ & $1$ & $0$ & $0$ \\
$19$ & $33$ & $3$ & $3$ & $3$ & $3$ & $3$ & $3$ & $4$ & $2$ & $3$ & $3$ & $0$ & $1$ & $0$ & $1$ & $1$ & $1$ & $1$ & $0$ & $1$ & $1$ & $1$ \\
$20$ & $22$ & $2$ & $3$ & $3$ & $3$ & $3$ & $4$ & $4$ & $2$ & $3$ & $3$ & $0$ & $0$ & $1$ & $1$ & $1$ & $1$ & $2$ & $0$ & $1$ & $0$ & $1$ \\
$21$ & $22$ & $-1$ & $-1$ & $-1$ & $-1$ & $-1$ & $0$ & $-1$ & $-2$ & $-2$ & $-1$ & $-1$ & $0$ & $0$ & $1$ & $0$ & $0$ & $0$ & $-1$ & $0$ & $-1$ & $-1$ \\
$22$ & $33$ & $2$ & $2$ & $3$ & $2$ & $2$ & $2$ & $3$ & $1$ & $1$ & $1$ & $1$ & $0$ & $0$ & $1$ & $0$ & $1$ & $1$ & $0$ & $1$ & $0$ & $0$ \\
\bottomrule
\end{tabular}\par
\endgroup
\end{landscape}
\begin{landscape}
\section{\texorpdfstring{The Gram matrix $Q_S$ of the N\'eron--Severi lattice $S$}
{The Gram matrix QS of the Neron--Severi lattice S}}\label{app:ns-gram}
\noindent We use the basis $\mathcal B=(s_0,k_1,\ldots,k_{21})$.\par\smallskip
\noindent $Q_S=(q_{ij})_{1\le i,j\le22}$. The central gap separates columns $1$--$11$ from columns $12$--$22$.\par\smallskip
\par\smallskip
\begingroup\centering
\footnotesize
\setlength{\tabcolsep}{2.6pt}
\renewcommand{\arraystretch}{1.03}
\begin{tabular}{c*{11}{r}@{\hspace{9pt}}*{11}{r}}
\toprule
$i\backslash j$ & \multicolumn{11}{c}{Columns $1$--$11$} & \multicolumn{11}{c}{Columns $12$--$22$} \\
\cmidrule(lr){2-12}\cmidrule(lr){13-23}
 & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$ & $11$ & $12$ & $13$ & $14$ & $15$ & $16$ & $17$ & $18$ & $19$ & $20$ & $21$ & $22$ \\
\midrule
$1$ & $-352$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $11$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ \\
$2$ & $0$ & $-28$ & $-30$ & $-30$ & $-26$ & $-26$ & $-26$ & $-41$ & $-26$ & $-30$ & $-30$ & $-8$ & $-8$ & $-7$ & $-8$ & $-7$ & $-8$ & $-7$ & $-7$ & $-7$ & $-8$ & $-8$ \\
$3$ & $0$ & $-30$ & $-36$ & $-34$ & $-30$ & $-30$ & $-30$ & $-47$ & $-30$ & $-34$ & $-34$ & $-9$ & $-9$ & $-9$ & $-9$ & $-8$ & $-8$ & $-9$ & $-9$ & $-8$ & $-8$ & $-9$ \\
$4$ & $0$ & $-30$ & $-34$ & $-36$ & $-30$ & $-30$ & $-30$ & $-47$ & $-30$ & $-34$ & $-34$ & $-9$ & $-8$ & $-8$ & $-9$ & $-9$ & $-9$ & $-8$ & $-9$ & $-9$ & $-8$ & $-9$ \\
$5$ & $0$ & $-26$ & $-30$ & $-30$ & $-28$ & $-26$ & $-26$ & $-41$ & $-26$ & $-30$ & $-30$ & $-7$ & $-7$ & $-7$ & $-8$ & $-7$ & $-7$ & $-8$ & $-8$ & $-8$ & $-8$ & $-8$ \\
$6$ & $0$ & $-26$ & $-30$ & $-30$ & $-26$ & $-28$ & $-26$ & $-41$ & $-26$ & $-30$ & $-30$ & $-8$ & $-8$ & $-7$ & $-7$ & $-8$ & $-7$ & $-8$ & $-7$ & $-8$ & $-7$ & $-8$ \\
$7$ & $0$ & $-26$ & $-30$ & $-30$ & $-26$ & $-26$ & $-28$ & $-41$ & $-26$ & $-30$ & $-30$ & $-7$ & $-7$ & $-8$ & $-8$ & $-8$ & $-8$ & $-8$ & $-7$ & $-7$ & $-7$ & $-8$ \\
$8$ & $0$ & $-41$ & $-47$ & $-47$ & $-41$ & $-41$ & $-41$ & $-66$ & $-41$ & $-47$ & $-47$ & $-12$ & $-12$ & $-12$ & $-12$ & $-12$ & $-12$ & $-12$ & $-12$ & $-12$ & $-12$ & $-11$ \\
$9$ & $0$ & $-26$ & $-30$ & $-30$ & $-26$ & $-26$ & $-26$ & $-41$ & $-28$ & $-30$ & $-30$ & $-8$ & $-7$ & $-8$ & $-7$ & $-8$ & $-7$ & $-7$ & $-8$ & $-7$ & $-8$ & $-8$ \\
$10$ & $0$ & $-30$ & $-34$ & $-34$ & $-30$ & $-30$ & $-30$ & $-47$ & $-30$ & $-36$ & $-34$ & $-8$ & $-9$ & $-8$ & $-8$ & $-9$ & $-9$ & $-9$ & $-9$ & $-8$ & $-9$ & $-9$ \\
$11$ & $0$ & $-30$ & $-34$ & $-34$ & $-30$ & $-30$ & $-30$ & $-47$ & $-30$ & $-34$ & $-36$ & $-8$ & $-9$ & $-9$ & $-9$ & $-9$ & $-8$ & $-8$ & $-8$ & $-9$ & $-9$ & $-9$ \\
\addlinespace[2pt]
$12$ & $11$ & $-8$ & $-9$ & $-9$ & $-7$ & $-8$ & $-7$ & $-12$ & $-8$ & $-8$ & $-8$ & $-4$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ \\
$13$ & $0$ & $-8$ & $-9$ & $-8$ & $-7$ & $-8$ & $-7$ & $-12$ & $-7$ & $-9$ & $-9$ & $-2$ & $-4$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ \\
$14$ & $0$ & $-7$ & $-9$ & $-8$ & $-7$ & $-7$ & $-8$ & $-12$ & $-8$ & $-8$ & $-9$ & $-2$ & $-2$ & $-4$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ \\
$15$ & $0$ & $-8$ & $-9$ & $-9$ & $-8$ & $-7$ & $-8$ & $-12$ & $-7$ & $-8$ & $-9$ & $-2$ & $-2$ & $-2$ & $-4$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ \\
$16$ & $0$ & $-7$ & $-8$ & $-9$ & $-7$ & $-8$ & $-8$ & $-12$ & $-8$ & $-9$ & $-9$ & $-2$ & $-2$ & $-2$ & $-2$ & $-4$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ \\
$17$ & $0$ & $-8$ & $-8$ & $-9$ & $-7$ & $-7$ & $-8$ & $-12$ & $-7$ & $-9$ & $-8$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-4$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ \\
$18$ & $0$ & $-7$ & $-9$ & $-8$ & $-8$ & $-8$ & $-8$ & $-12$ & $-7$ & $-9$ & $-8$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-4$ & $-2$ & $-2$ & $-2$ & $-2$ \\
$19$ & $0$ & $-7$ & $-9$ & $-9$ & $-8$ & $-7$ & $-7$ & $-12$ & $-8$ & $-9$ & $-8$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-4$ & $-2$ & $-2$ & $-2$ \\
$20$ & $0$ & $-7$ & $-8$ & $-9$ & $-8$ & $-8$ & $-7$ & $-12$ & $-7$ & $-8$ & $-9$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-4$ & $-2$ & $-2$ \\
$21$ & $0$ & $-8$ & $-8$ & $-8$ & $-8$ & $-7$ & $-7$ & $-12$ & $-8$ & $-9$ & $-9$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-4$ & $-2$ \\
$22$ & $0$ & $-8$ & $-9$ & $-9$ & $-8$ & $-8$ & $-8$ & $-11$ & $-8$ & $-9$ & $-9$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-4$ \\
\bottomrule
\end{tabular}\par
\endgroup
\end{landscape}

\begin{landscape}
\section{Intersection matrix of twenty conics and two Frobenius graphs}
\label{app:curve-gram}
The rows and columns use the same basis, in the following order.
\[
\begin{aligned}
\mathcal C=(&C_{29},C_{45},C_{43},C_3,C_{26},C_5,C_{13},C_7,C_{28},C_9,C_{10},\\
            &C_{11},C_{12},C_{14},C_{15},C_{17},C_{20},C_{22},C_{24},C_{16},
              \Gamma_{\phi},\Gamma_{j\phi}).
\end{aligned}
\]
Write $Q_{\mathcal C}=((D_i\cdot D_j))_{1\le i,j\le22}$, where $D_i$ is
the $i$th member of $\mathcal C$.
\par\smallskip
\begingroup\centering
\fontsize{9}{10.6}\selectfont
\setlength{\tabcolsep}{2.9pt}
\renewcommand{\arraystretch}{0.94}
\begin{tabular}{c*{11}{r}@{\hspace{10pt}}*{11}{r}}
\toprule
$i\backslash j$ & \multicolumn{11}{c}{Columns $1$--$11$} & \multicolumn{11}{c}{Columns $12$--$22$} \\
\cmidrule(lr){2-12}\cmidrule(lr){13-23}
 & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$ & $11$ & $12$ & $13$ & $14$ & $15$ & $16$ & $17$ & $18$ & $19$ & $20$ & $21$ & $22$ \\
\midrule
$1$ & $-2$ & $1$ & $0$ & $1$ & $0$ & $1$ & $0$ & $1$ & $0$ & $0$ & $1$ & $0$ & $1$ & $0$ & $1$ & $0$ & $1$ & $0$ & $1$ & $0$ & $91$ & $97$ \\
$2$ & $1$ & $-2$ & $1$ & $0$ & $0$ & $0$ & $0$ & $0$ & $2$ & $0$ & $0$ & $1$ & $0$ & $0$ & $1$ & $1$ & $0$ & $1$ & $0$ & $0$ & $27$ & $28$ \\
$3$ & $0$ & $1$ & $-2$ & $0$ & $1$ & $0$ & $0$ & $0$ & $0$ & $1$ & $0$ & $0$ & $1$ & $1$ & $1$ & $0$ & $1$ & $1$ & $1$ & $0$ & $91$ & $97$ \\
$4$ & $1$ & $0$ & $0$ & $-2$ & $1$ & $1$ & $0$ & $0$ & $1$ & $1$ & $0$ & $0$ & $0$ & $1$ & $1$ & $1$ & $1$ & $1$ & $1$ & $0$ & $56$ & $57$ \\
$5$ & $0$ & $0$ & $1$ & $1$ & $-2$ & $0$ & $1$ & $1$ & $1$ & $0$ & $1$ & $0$ & $0$ & $0$ & $0$ & $1$ & $0$ & $1$ & $0$ & $0$ & $46$ & $46$ \\
$6$ & $1$ & $0$ & $0$ & $1$ & $0$ & $-2$ & $1$ & $0$ & $1$ & $0$ & $1$ & $1$ & $0$ & $1$ & $1$ & $0$ & $1$ & $0$ & $0$ & $0$ & $34$ & $40$ \\
$7$ & $0$ & $0$ & $0$ & $0$ & $1$ & $1$ & $-2$ & $1$ & $0$ & $1$ & $1$ & $0$ & $1$ & $0$ & $0$ & $1$ & $0$ & $1$ & $1$ & $1$ & $91$ & $97$ \\
$8$ & $1$ & $0$ & $0$ & $0$ & $1$ & $0$ & $1$ & $-2$ & $1$ & $0$ & $0$ & $1$ & $1$ & $1$ & $1$ & $1$ & $1$ & $1$ & $1$ & $1$ & $34$ & $40$ \\
$9$ & $0$ & $2$ & $0$ & $1$ & $1$ & $1$ & $0$ & $1$ & $-2$ & $1$ & $1$ & $1$ & $1$ & $1$ & $0$ & $0$ & $1$ & $0$ & $1$ & $1$ & $64$ & $69$ \\
$10$ & $0$ & $0$ & $1$ & $1$ & $0$ & $0$ & $1$ & $0$ & $1$ & $-2$ & $1$ & $1$ & $0$ & $1$ & $1$ & $0$ & $1$ & $0$ & $0$ & $0$ & $34$ & $40$ \\
$11$ & $1$ & $0$ & $0$ & $0$ & $1$ & $1$ & $1$ & $0$ & $1$ & $1$ & $-2$ & $1$ & $0$ & $1$ & $1$ & $1$ & $1$ & $1$ & $1$ & $0$ & $56$ & $56$ \\
\addlinespace[2pt]
$12$ & $0$ & $1$ & $0$ & $0$ & $0$ & $1$ & $0$ & $1$ & $1$ & $1$ & $1$ & $-2$ & $1$ & $0$ & $0$ & $1$ & $0$ & $1$ & $0$ & $1$ & $91$ & $96$ \\
$13$ & $1$ & $0$ & $1$ & $0$ & $0$ & $0$ & $1$ & $1$ & $1$ & $0$ & $0$ & $1$ & $-2$ & $1$ & $1$ & $0$ & $1$ & $0$ & $0$ & $0$ & $56$ & $56$ \\
$14$ & $0$ & $0$ & $1$ & $1$ & $0$ & $1$ & $0$ & $1$ & $1$ & $1$ & $1$ & $0$ & $1$ & $-2$ & $0$ & $1$ & $0$ & $1$ & $0$ & $1$ & $28$ & $28$ \\
$15$ & $1$ & $1$ & $1$ & $1$ & $0$ & $1$ & $0$ & $1$ & $0$ & $1$ & $1$ & $0$ & $1$ & $0$ & $-2$ & $1$ & $0$ & $1$ & $0$ & $1$ & $63$ & $68$ \\
$16$ & $0$ & $1$ & $0$ & $1$ & $1$ & $0$ & $1$ & $1$ & $0$ & $0$ & $1$ & $1$ & $0$ & $1$ & $1$ & $-2$ & $1$ & $0$ & $0$ & $0$ & $45$ & $51$ \\
$17$ & $1$ & $0$ & $1$ & $1$ & $0$ & $1$ & $0$ & $1$ & $1$ & $1$ & $1$ & $0$ & $1$ & $0$ & $0$ & $1$ & $-2$ & $1$ & $0$ & $1$ & $29$ & $28$ \\
$18$ & $0$ & $1$ & $1$ & $1$ & $1$ & $0$ & $1$ & $1$ & $0$ & $0$ & $1$ & $1$ & $0$ & $1$ & $1$ & $0$ & $1$ & $-2$ & $0$ & $0$ & $45$ & $50$ \\
$19$ & $1$ & $0$ & $1$ & $1$ & $0$ & $0$ & $1$ & $1$ & $1$ & $0$ & $1$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-2$ & $0$ & $45$ & $50$ \\
$20$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$ & $1$ & $1$ & $0$ & $0$ & $1$ & $0$ & $1$ & $1$ & $0$ & $1$ & $0$ & $0$ & $-2$ & $56$ & $57$ \\
$21$ & $91$ & $27$ & $91$ & $56$ & $46$ & $34$ & $91$ & $34$ & $64$ & $34$ & $56$ & $91$ & $56$ & $28$ & $63$ & $45$ & $29$ & $45$ & $45$ & $56$ & $-2$ & $21$ \\
$22$ & $97$ & $28$ & $97$ & $57$ & $46$ & $40$ & $97$ & $40$ & $69$ & $40$ & $56$ & $96$ & $56$ & $28$ & $68$ & $51$ & $28$ & $50$ & $50$ & $57$ & $21$ & $-2$ \\
\bottomrule
\end{tabular}\par
\endgroup
\end{landscape}

\raggedbottom
\section{Integral coordinates for degree-eight classes and their stabilizer}\label{app:degree-eight-classes}

Let $M_\alpha=A_\alpha$ and $M_\beta=A_\beta$ be the lattice matrices in Appendices~\ref{app:ns-action-alpha} and
\ref{app:ns-action-beta}. The subgroup $K_{20}\cong M_{20}$ fixing labels 3 and 4
in the natural action on 22 points is generated, for example, by the following four group words.
{\small
\begin{align*}
g_1&=M_\alpha M_\beta^{-2}M_\alpha M_\beta^2M_\alpha,\\
g_2&=M_\alpha M_\beta M_\alpha M_\beta^2M_\alpha M_\beta^{-1}M_\alpha,\\
g_3&=(M_\beta^{-1}M_\alpha)^3(M_\beta M_\alpha)^2M_\beta,\\
g_4&=M_\beta^{-1}M_\alpha M_\beta M_\alpha M_\beta^{-2}M_\alpha
      (M_\beta M_\alpha)^3M_\beta^{-1}.
\end{align*}}
These words generate the pointwise stabilizer of labels 3 and 4 in the action on 22 points, so
$|K_{20}|=960$. The invariant lattice $S^{K_{20}}$ is saturated of rank three, and its Gram matrix
in the following basis $(L,V,W)$ is
\begin{equation}\label{eq:m20-fixed-gram}
 \begin{pmatrix}
 -2860&22&968\\22&-4&24\\968&24&-584
 \end{pmatrix},\qquad \det=19360.
\end{equation}
The column coordinates in the marked basis $\mathcal B=(s_0,k_1,\ldots,k_{21})$ are
{\small
\begin{align*}
L={}&(2,44,22,-22,0,-22,0,-22,-22,0,0,22,-11,11,-11,44,0,11,22,33,0,0)^t,\\
V={}&(0,-2,2,0,0,0,0,0,0,0,0,0,0,-1,0,0,1,-1,-1,0,1,0)^t,\\
W={}&(0,-8,-32,2,2,2,2,2,2,2,2,17,17,13,16,-6,1,12,12,-4,0,14)^t.
\end{align*}}
The greatest common divisor of all $3\times3$ minors of the $22\times3$ matrix of columns is one,
so this sublattice is saturated.
Two primitive classes of square eight in this lattice,
\[
 H_-=2L+38V+5W,\qquad H_+=2L+44V+5W
\]
have the following coordinates in the marked basis $\mathcal B=(s_0,k_1,\ldots,k_{21})$:
{\small
\begin{align*}
H_-={}&(4,-28,-40,-34,10,-34,10,-34,-34,10,10,129,63,49,\\
       &\hspace{35mm}58,58,43,44,66,46,38,70)^t,\\
H_+={}&(4,-40,-28,-34,10,-34,10,-34,-34,10,10,129,63,43,\\
       &\hspace{35mm}58,58,49,38,60,46,44,70)^t.
\end{align*}}
Direct computation using $Q_S$ gives
\begin{equation}\label{eq:Hpm-data}
 H_-^2=H_+^2=8,\qquad (H_-,H_+)=80,\qquad H_-+H_+=2h
\end{equation}

Putting $D=A_\alpha(H_-)$ gives
{\small
\begin{align*}
D={}&(4,-34,-34,-34,10,-34,10,-34,-40,10,10,132,63,52,\\
     &\hspace{35mm}58,61,46,41,66,46,44,73)^t,\\
\varrho:=\frac{D-H_-}{3}={}&(0,-2,2,0,0,0,0,0,-2,0,0,1,0,1,0,1,1,-1,0,0,2,1)^t.
\end{align*}}
Then
\begin{equation}\label{eq:alpha-bridge-data}
 D^2=8,\quad (H_-,D)=44,\quad \varrho^2=-8,\quad(H_-,\varrho)=12,
 \quad A_\alpha(\varrho)=-\varrho.
\end{equation}
\Needspace{6\baselineskip}
Thus, on $\langle H_-,\varrho\rangle$, the matrix $A_\alpha$ is the $(-8)$-reflection
$x\mapsto x+(x,\varrho)\varrho/4$. The computation of the generated group
in the faithful action on 22 points, as in Lemma~\ref{lem:degree-eight-lattice}, gives
\begin{equation}\label{eq:m20-plus-alpha}
 |\langle K_{20},A_\alpha\rangle|=443{,}520=|M_{22}|
\end{equation}

\section{Supplementary computational material}\label{app:computational-materials}
The finite field arithmetic, lattice computations, curve intersection computations and computations of generated groups used in the paper
can all be reproduced using arithmetic over the integers or finite fields.
The accompanying computational material contains the required coefficient
tables and code for recomputation. It is supplied in \path{anc/calculations/}
in the source package and separately as
\path{m22_char11_calculations_en_20261117.zip}.
The paths below are relative to the root of this computational material.
The accompanying \path{README.md} describes the environment and procedures.
The main entry points are listed below.
\begingroup
\small
\renewcommand{\arraystretch}{1.12}
\begin{longtable}{>{\raggedright\arraybackslash}p{48mm}>{\raggedright\arraybackslash}p{\dimexpr0.98\textwidth-48mm-4\tabcolsep\relax}}
\toprule
Mathematical content & Supplementary files \\
\midrule
\endfirsthead
\toprule
Mathematical content & Supplementary files (continued) \\
\midrule
\endhead
\bottomrule
\endfoot
Smoothness of the degree-8 model and finite field computations & \path{scripts/verify_k3_degree8.py} \\
The $\NS$ lattice and generating matrices of $M_{22}$ & \path{scripts/generate_m22_k3_lattice_action.py} \\
Coefficients and identities for the intermediate involution $\alpha_X$ &
\path{output/cremona/alpha_degree11_c3_compact_formula.json},
\path{scripts/verify_alpha_degree11_involution_bigint_exact.py} \\
Sparse formula and coefficient identities for the order-5 generator &
\path{scripts/compact_order5_generator_formula.py},
\path{scripts/verify_order5_generator_symbolic.py} \\
Degree lower bound and obstruction to monomial formulas &
\path{output/cremona/order5_lower_degree_obstruction.json},
\path{scripts/certify_order5_group_and_monomial_obstruction.py} \\
Equations of the 176 conics and the selected basis &
\path{output/cremona/all_176_conics.json} \\
Intersection matrix of the curve basis and transfer of the marking &
\path{output/cremona/corrected_frobenius_graph_ns_gram22.csv},
\path{output/cremona/corrected_frobenius_graph_transport.json},
\path{output/cremona/corrected_coordinate_m20_full_ns_certificate.json} \\
Explicit rational correspondence between the double Kummer model and the degree-8 model &
\path{output/cremona/double_kummer_inverse_tuple.json} \\
Self-intersections and mutual intersection of the Frobenius graphs &
\path{scripts/certify_frobenius_graph_smooth_rational.py},
\path{scripts/certify_frobenius_graph_mutual_intersection.py} \\
Intersection vectors of image curves and the action on the full $\NS$ lattice &
\path{output/cremona/alpha_images_vs_176_conics_intersections.csv},
\path{output/cremona/alpha_full_ns_action_certificate.json} \\
\end{longtable}
\endgroup

The large coefficient tables and normal-word lists are included in the electronic supplement.
The following SHA--256 values identify the files. For the split normal-word list, the hash refers to the parts concatenated in filename order.
\begin{center}
\scriptsize
\renewcommand{\arraystretch}{1.1}
\begin{tabularx}{0.98\textwidth}{>{\raggedright\arraybackslash}p{59mm}X}
\toprule
File & SHA--256 \\
\midrule
\path{output/matrices/12M22G1-f121r24aB0.g1.gap} &
\texttt{0476bf26e81ee95a3e8c1d0f847454f2}\newline
\texttt{c9515d0fc30604f6669054fcd9c59edb} \\
\path{output/matrices/12M22G1-f121r24aB0.g2.gap} &
\texttt{9a14d7b221be4d351cd551cb436a04f0}\newline
\texttt{84107dcbb7209779703e12b2983857bb} \\
\path{output/cremona/alpha_degree11_c3_compact_formula.json} &
\texttt{22e3d1506654a7810831c4a50660922a}\newline
\texttt{2462be73469120c8b48b1651b40e8523} \\
\path{output/cremona/order5_m22_generator_compact_formula.json} &
\texttt{28212e6bb12a86bf28293781b326bdfb}\newline
\texttt{202f76ea90430d0489065d8bcb591095} \\
\path{output/cremona/all_176_conics.json} &
\texttt{ed3be30c17e05773c1554a1787fbe1c8}\newline
\texttt{d73bc9aea1896e1275536e06ce52ca6c} \\
\path{output/cremona/corrected_frobenius_graph_ns_gram22.csv} &
\texttt{cc98924d810195f8de23decaac13d06a}\newline
\texttt{210d8c96dd691953d7152922c5b10921} \\
\path{output/cremona/double_kummer_inverse_tuple.json} &
\texttt{c5e33a0973bb83431e2ebba382e9e4e}\newline
\texttt{646d2d96e6622bb7ba5bc86ebc11ff0c4} \\
\path{output/cremona/m22_bfs_normal_words/}\newline(concatenated parts) &
\texttt{fc3ca85ac82ae9cdbdb06ed18cfff7ee}\newline
\texttt{9925b37362addadfb1a86ddb97ba5c29} \\
\bottomrule
\end{tabularx}
\end{center}

The earlier list of normal words in two generators is retained as supplementary material,
but the full action in the paper is specified directly by substitution in the three generating symbols of \eqref{eq:all-cremona-recursion}.

\subsection*{Additional data for the degree lower bound and the normalizer}
The degree lower-bound computation also gives the following ranks.
\[
\begin{array}{c|rrrrr}
m&6&7&8&9&10\\ \hline
\dim\mathcal R_m&146&198&258&326&402\\
\text{rank of the evaluation matrix}&876&1188&1548&1956&2412
\end{array}
\]
Only the degree-10 row is used in the proof in the main text.
The evaluation matrix is reconstructed by \path{scripts/interpolate_order5_m22_generator.py}
from \path{output/cremona/x8_f121_k20_point_action.json} and
\path{output/cremona/alpha_degree11_complete_point_action.json}.
The point indices are shuffled using Python's random generator with seed 20260913, and the first 512 points are used.
At each point, the first nonzero coordinate of the image is chosen as the pivot.
Computing the normalizer of $E$ in the faithful 22-point permutation action also gives
$|N_{M_{22}}(E)|=1920$, but Proposition~\ref{prop:monomial-obstruction}
follows from simplicity without using this order.

\subsection*{Reproducing the computations}
The coefficient identities in the paper are checked by comparing coefficients of normal forms
in a quotient ring over a finite field, rather than by evaluation at finitely many points.
The identities for the Kummer correspondence also follow by verifying that, after reducing the degree in $Z$ to at most~1,
each coefficient has degree at most~100 in each of $U,V$ and vanishes at all $121^2$ points of $k_2^2$.
Since the degree in each variable is less than~121, successive application of the bound on the number of roots of a univariate polynomial
shows that this evaluation proves polynomial identities.
Lattice isometries, basis indices, group orders and the rank tests for the degree lower bound are likewise computed over the integers or finite fields.
Finding candidates by a search and verifying identities and integral conditions for those candidates are separate stages.
The filenames and hashes above identify the input data; they do not themselves replace mathematical proofs.

The online sources listed below were accessed on November 17, 2026.

\end{document}